\documentclass[11pt,reqno]{amsart}

\usepackage[margin=0.90in,footskip=24pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,multirow,tabularx,longtable}
\usepackage{graphicx}
\usepackage[table]{xcolor}
\usepackage{enumitem}
\usepackage{verbatim,fancyvrb}
\usepackage{microtype}
\AddToHook{env/verbatim/begin}{\microtypesetup{protrusion=false}}
\AddToHook{env/Verbatim/begin}{\microtypesetup{protrusion=false}}
\usepackage{placeins}
\usepackage{flafter}
\usepackage{float}
\newfloat{paperbox}{htbp}{lob}
\usepackage{needspace}
\usepackage{etoolbox}
\usepackage{newunicodechar}
\newunicodechar{₀}{\ifmmode_0\else\textsubscript{0}\fi}
\newunicodechar{₁}{\ifmmode_1\else\textsubscript{1}\fi}
\newunicodechar{₂}{\ifmmode_2\else\textsubscript{2}\fi}
\newunicodechar{₃}{\ifmmode_3\else\textsubscript{3}\fi}
\newunicodechar{₄}{\ifmmode_4\else\textsubscript{4}\fi}
\newunicodechar{₅}{\ifmmode_5\else\textsubscript{5}\fi}
\newunicodechar{₆}{\ifmmode_6\else\textsubscript{6}\fi}
\newunicodechar{₇}{\ifmmode_7\else\textsubscript{7}\fi}
\newunicodechar{₈}{\ifmmode_8\else\textsubscript{8}\fi}
\newunicodechar{₉}{\ifmmode_9\else\textsubscript{9}\fi}
\newunicodechar{⁰}{\ifmmode^0\else\textsuperscript{0}\fi}
\newunicodechar{⁴}{\ifmmode^4\else\textsuperscript{4}\fi}
\newunicodechar{⁵}{\ifmmode^5\else\textsuperscript{5}\fi}
\newunicodechar{⁶}{\ifmmode^6\else\textsuperscript{6}\fi}
\newunicodechar{⁷}{\ifmmode^7\else\textsuperscript{7}\fi}
\newunicodechar{⁸}{\ifmmode^8\else\textsuperscript{8}\fi}
\newunicodechar{⁹}{\ifmmode^9\else\textsuperscript{9}\fi}
\newunicodechar{ᵃ}{\ifmmode^a\else\textsuperscript{a}\fi}
\newunicodechar{ᵇ}{\ifmmode^b\else\textsuperscript{b}\fi}
\newunicodechar{ᶜ}{\ifmmode^c\else\textsuperscript{c}\fi}
\newunicodechar{ᵈ}{\ifmmode^d\else\textsuperscript{d}\fi}
\newunicodechar{ᵉ}{\ifmmode^e\else\textsuperscript{e}\fi}
\newunicodechar{ᶠ}{\ifmmode^f\else\textsuperscript{f}\fi}
\newunicodechar{ᵍ}{\ifmmode^g\else\textsuperscript{g}\fi}
\newunicodechar{ʰ}{\ifmmode^h\else\textsuperscript{h}\fi}
\newunicodechar{ⁱ}{\ifmmode^i\else\textsuperscript{i}\fi}
\newunicodechar{ʲ}{\ifmmode^j\else\textsuperscript{j}\fi}
\newunicodechar{ᵏ}{\ifmmode^k\else\textsuperscript{k}\fi}
\newunicodechar{ˡ}{\ifmmode^l\else\textsuperscript{l}\fi}
\newunicodechar{ᵐ}{\ifmmode^m\else\textsuperscript{m}\fi}
\newunicodechar{ⁿ}{\ifmmode^n\else\textsuperscript{n}\fi}
\newunicodechar{ᵒ}{\ifmmode^o\else\textsuperscript{o}\fi}
\newunicodechar{ᵖ}{\ifmmode^p\else\textsuperscript{p}\fi}
\newunicodechar{ʳ}{\ifmmode^r\else\textsuperscript{r}\fi}
\newunicodechar{ˢ}{\ifmmode^s\else\textsuperscript{s}\fi}
\newunicodechar{ᵗ}{\ifmmode^t\else\textsuperscript{t}\fi}
\newunicodechar{ᵘ}{\ifmmode^u\else\textsuperscript{u}\fi}
\newunicodechar{ᵛ}{\ifmmode^v\else\textsuperscript{v}\fi}
\newunicodechar{ʷ}{\ifmmode^w\else\textsuperscript{w}\fi}
\newunicodechar{ˣ}{\ifmmode^x\else\textsuperscript{x}\fi}
\newunicodechar{ʸ}{\ifmmode^y\else\textsuperscript{y}\fi}
\newunicodechar{ᶻ}{\ifmmode^z\else\textsuperscript{z}\fi}
\newunicodechar{ᵀ}{\ifmmode^T\else\textsuperscript{T}\fi}
\newunicodechar{⁺}{\ifmmode^+\else\textsuperscript{+}\fi}
\newunicodechar{⁻}{\ifmmode^-\else\textsuperscript{-}\fi}
\newunicodechar{ᐟ}{\ifmmode\text{\textsuperscript{/}}\else\textsuperscript{/}\fi}
\newunicodechar{⁄}{/}
\newunicodechar{∕}{/}
\newunicodechar{⊗}{\ifmmode\otimes\else$\otimes$\fi}
\newunicodechar{⊕}{\ifmmode\oplus\else$\oplus$\fi}
\newunicodechar{⊖}{\ifmmode\ominus\else$\ominus$\fi}
\newunicodechar{⊘}{\ifmmode\oslash\else$\oslash$\fi}
\newunicodechar{⊙}{\ifmmode\odot\else$\odot$\fi}
\newunicodechar{†}{\ifmmode\dagger\else\textdagger\fi}
\newunicodechar{ℏ}{\ifmmode\hbar\else$\hbar$\fi}
\newunicodechar{⟪}{\ifmmode\langle\!\langle\else$\langle\!\langle$\fi}
\newunicodechar{⟫}{\ifmmode\rangle\!\rangle\else$\rangle\!\rangle$\fi}
\newunicodechar{‖}{\ifmmode\Vert\else$\Vert$\fi}
\newunicodechar{′}{\ifmmode\text{$'$}\else$'$\fi}
\newunicodechar{″}{\ifmmode\text{$''$}\else$''$\fi}
\newunicodechar{‴}{\ifmmode\text{$'''$}\else$'''$\fi}
\newunicodechar{⪯}{\ifmmode\preceq\else$\preceq$\fi}
\newunicodechar{⪰}{\ifmmode\succeq\else$\succeq$\fi}
\newunicodechar{≼}{\ifmmode\preccurlyeq\else$\preccurlyeq$\fi}
\newunicodechar{≽}{\ifmmode\succcurlyeq\else$\succcurlyeq$\fi}
\newunicodechar{≺}{\ifmmode\prec\else$\prec$\fi}
\newunicodechar{≻}{\ifmmode\succ\else$\succ$\fi}
\newunicodechar{≾}{\ifmmode\precsim\else$\precsim$\fi}
\newunicodechar{≿}{\ifmmode\succsim\else$\succsim$\fi}
\newunicodechar{⊢}{\ifmmode\vdash\else$\vdash$\fi}
\newunicodechar{⊣}{\ifmmode\dashv\else$\dashv$\fi}
\newunicodechar{⊨}{\ifmmode\models\else$\models$\fi}
\newunicodechar{⊩}{\ifmmode\Vdash\else$\Vdash$\fi}
\newunicodechar{⊬}{\ifmmode\nvdash\else$\nvdash$\fi}
\newunicodechar{⊭}{\ifmmode\nvDash\else$\nvDash$\fi}
\newunicodechar{⟦}{\ifmmode[\![\else$[\![$\fi}
\newunicodechar{⟧}{\ifmmode]\!]\else$]\!]$\fi}
\newunicodechar{⊸}{\ifmmode\multimap\else$\multimap$\fi}
\newunicodechar{⇓}{\ifmmode\Downarrow\else$\Downarrow$\fi}
\newunicodechar{⇑}{\ifmmode\Uparrow\else$\Uparrow$\fi}
\newunicodechar{⟶}{\ifmmode\longrightarrow\else$\longrightarrow$\fi}
\newunicodechar{⟹}{\ifmmode\Longrightarrow\else$\Longrightarrow$\fi}
\newunicodechar{⟺}{\ifmmode\Longleftrightarrow\else$\Longleftrightarrow$\fi}
\newunicodechar{□}{\ifmmode\square\else$\square$\fi}
\newunicodechar{◇}{\ifmmode\lozenge\else$\lozenge$\fi}
\newunicodechar{⇌}{\ifmmode\rightleftharpoons\else$\rightleftharpoons$\fi}
\newunicodechar{⊻}{\ifmmode\veebar\else$\veebar$\fi}
\newunicodechar{ℋ}{\ifmmode\mathcal{H}\else$\mathcal{H}$\fi}
\newunicodechar{ℒ}{\ifmmode\mathcal{L}\else$\mathcal{L}$\fi}
\usepackage[
  colorlinks=true,
  linkcolor=navy,
  citecolor=navy,
  urlcolor=navy,
]{hyperref}
\hypersetup{
  pdftitle={Effective Polynomial Threshold, Source-and-Sink-Free Extremality, n = kr + 1 Classification, and n = 3k Non-Uniqueness for k-Geodetic Digraphs},
  pdfauthor={Tyler B. Hughes},
  pdfsubject={MSC 2020: 05C35, 05C20, 05C38},
  pdfkeywords={k-geodetic digraphs, Turan problem, extremal digraphs, Menger theorem, Lean 4}
}

\definecolor{navy}{HTML}{1B4F72}
\definecolor{rulegray}{HTML}{C6D2DC}
\definecolor{codebg}{HTML}{F7F9FB}
\providecolor{hcsNavy}{HTML}{1B4F72}
\providecolor{hcsLinkBlue}{HTML}{0055CC}
\providecolor{hcsDarkNavy}{HTML}{163A54}
\providecolor{hcsGold}{HTML}{D49B1A}
\providecolor{hcsAmberInk}{HTML}{8A5A00}
\providecolor{hcsAmberBg}{HTML}{FDF6E7}
\providecolor{hcsGreen}{HTML}{1E6B45}
\providecolor{hcsGreenBg}{HTML}{EAF5EF}
\providecolor{hcsRed}{HTML}{A62626}
\providecolor{hcsRedBg}{HTML}{FCEAEA}
\providecolor{hcsTint}{HTML}{EDF3F7}
\providecolor{hcsPanel}{HTML}{F2F4F6}
\providecolor{hcsRule}{HTML}{A6BCCB}
\providecolor{hcsMuted}{HTML}{4A5568}
\providecolor{hcsInk}{HTML}{1A1A1A}

\makeatletter
\renewcommand{\section}{\@startsection{section}{1}{\z@}%
  {2.2ex \@plus 0.6ex \@minus 0.2ex}%
  {1.1ex \@plus 0.2ex}%
  {\normalfont\large\bfseries}}
\renewcommand{\subsection}{\@startsection{subsection}{2}{\z@}%
  {1.6ex \@plus 0.4ex \@minus 0.2ex}%
  {0.7ex \@plus 0.2ex}%
  {\normalfont\normalsize\bfseries}}
\renewcommand{\paragraph}{\@startsection{paragraph}{4}{\z@}%
  {1.2ex \@plus 0.3ex \@minus 0.1ex}%
  {-0.6em}%
  {\normalfont\normalsize\bfseries}}
\mathchardef\paper@comma=\mathcode`\,
\mathcode`\,="8000
{\catcode`\,=\active \gdef,{\paper@comma\penalty200\relax}}
\AtBeginEnvironment{Verbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{BVerbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{LVerbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{SaveVerbatim}{\mathcode`\,=\paper@comma}
\apptocmd{\FV@CatCodes}{\mathcode`\,=\paper@comma}{}{}
\AtBeginEnvironment{theorem}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{proposition}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{lemma}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{corollary}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{conjecture}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{mainresult}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\def\LT@makecaption#1#2#3{%
  \LT@mcol\LT@cols c{\hbox to\z@{\hss\parbox[t]\LTcapwidth{%
    \centering\footnotesize\textsc{#1{#2.}}\enspace #3\endgraf\vskip\baselineskip}%
  \hss}}}
\makeatother

\newenvironment{highlightbox}[1][]{\par\medskip\noindent\ignorespaces}{\par\medskip}

\providecommand{\datesbox}[2]{}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}

\newtheorem{conjecture}[theorem]{Conjecture}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\theoremstyle{remark}

\theoremstyle{plain}

\usepackage{needspace}
\usepackage{flushend}

\makeatletter
\let\paper@resizebox\resizebox
\newsavebox\paper@fitbox
\newdimen\paper@fitwd
\newcount\paper@permille
\def\paper@fitid{0}
\def\paper@fitlog#1{\typeout{table-fit: id=\paper@fitid\space mode=#1 permille=\the\paper@permille}}
\def\paper@fittry#1#2{\sbox\paper@fitbox{#1#2}%
  \ifdim\wd\paper@fitbox>\paper@fitwd\relax\else\paper@permille=1000\relax\fi}
\newcommand\papertablefit[1]{\def\paper@fitid{#1}\gdef\paper@lastfitid{#1}%
  \columnwidth\linewidth\let\resizebox\paper@tableresizebox}
\gdef\paper@lastfitid{0}
\newsavebox\paper@rotbox

\def\paper@tableresizebox{\@ifstar{\paper@resizebox*}{\paper@fitresize}}
\def\paper@fitresize#1#2#3{\def\@tempa{#2}\def\@tempb{!}%
  \ifx\@tempa\@tempb\paper@fit{#1}{#3}\else\paper@resizebox{#1}{#2}{#3}\fi}
\def\paper@fit#1#2{\setlength\paper@fitwd{#1}\paper@permille=0\relax
  \paper@fittry{\small}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{small}\else
  \paper@fittry{\footnotesize}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{footnotesize}\else
  \paper@fittry{}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{natural}\else
  \paper@fittry{\setlength\tabcolsep{0.5\tabcolsep}}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{tabcolsep}\else
  \paper@permille=\numexpr\paper@fitwd*1000/\wd\paper@fitbox\relax
  \paper@fitlog{shrink}%
  \sbox\paper@fitbox{\paper@resizebox{\paper@fitwd}{!}{\usebox\paper@fitbox}}%
  \fi\fi\fi\fi
  \usebox\paper@fitbox}
\makeatother

\providecommand{\val}[1]{%
  \ifstrequal{#1}{a0_k2}{196}{%
  \ifstrequal{#1}{a0_k3}{729}{%
  \ifstrequal{#1}{a0_k4}{1936}{%
  \ifstrequal{#1}{a0_k5}{4225}{%
  \ifstrequal{#1}{a0_k6}{8100}{%
  \ifstrequal{#1}{case2_tuples}{6450}{%
  \ifstrequal{#1}{class_inv_graphs}{285}{%
  \ifstrequal{#1}{class_k2_graphs}{65}{%
  \ifstrequal{#1}{class_k3_graphs}{250}{%
  \ifstrequal{#1}{class_total_graphs}{315}{%
  \ifstrequal{#1}{coboundary_gadgets}{45}{%
  \ifstrequal{#1}{collision_k_count}{8}{%
  \ifstrequal{#1}{d0_k2}{199{,}920}{%
  \ifstrequal{#1}{d0_k3}{7{,}103{,}376}{%
  \ifstrequal{#1}{d0_k4}{100{,}013{,}760}{%
  \ifstrequal{#1}{d0_k5}{812{,}847{,}750}{%
  \ifstrequal{#1}{d0_k6}{4{,}599{,}504{,}000}{%
  \ifstrequal{#1}{exchange_tuples}{213{,}444}{%
  \ifstrequal{#1}{hk_k_count}{18}{%
  \ifstrequal{#1}{ineq_k_count}{499}{%
  \ifstrequal{#1}{ineq_k_max}{500}{%
  \ifstrequal{#1}{j1_k2}{13{,}328}{%
  \ifstrequal{#1}{j1_k3}{253{,}692}{%
  \ifstrequal{#1}{j1_k4}{2{,}222{,}528}{%
  \ifstrequal{#1}{j1_k5}{12{,}315{,}875}{%
  \ifstrequal{#1}{j1_k6}{50{,}544{,}000}{%
  \ifstrequal{#1}{lb_triples}{402}{%
  \ifstrequal{#1}{m1_k2}{784}{%
  \ifstrequal{#1}{m1_k3}{8748}{%
  \ifstrequal{#1}{m1_k4}{54{,}208}{%
  \ifstrequal{#1}{m1_k5}{232{,}375}{%
  \ifstrequal{#1}{m1_k6}{777{,}600}{%
  \ifstrequal{#1}{ratio_ceil_k2}{95{,}292}{%
  \ifstrequal{#1}{ratio_ceil_k3}{36{,}178}{%
  \ifstrequal{#1}{ratio_ceil_k4}{22{,}744}{%
  \ifstrequal{#1}{ratio_ceil_k5}{17{,}321}{%
  \ifstrequal{#1}{ratio_ceil_k6}{14{,}466}{%
  \ifstrequal{#1}{sc_tuples}{38{,}759}{%
  \ifstrequal{#1}{t1_int_k3}{3}{%
  \ifstrequal{#1}{t1_int_k4}{6}{%
  \ifstrequal{#1}{t1_int_k5}{9}{%
  \ifstrequal{#1}{t1_int_k6}{12}{%
  \ifstrequal{#1}{t1_m_k3}{12}{%
  \ifstrequal{#1}{t1_m_k4}{15}{%
  \ifstrequal{#1}{t1_m_k5}{18}{%
  \ifstrequal{#1}{t1_m_k6}{21}{%
  \ifstrequal{#1}{t1_n_k3}{9}{%
  \ifstrequal{#1}{t1_n_k4}{12}{%
  \ifstrequal{#1}{t1_n_k5}{15}{%
  \ifstrequal{#1}{t1_n_k6}{18}{%
  \ifstrequal{#1}{t1_tree_a0_k3}{7}{%
  \ifstrequal{#1}{t1_tree_a0_k4}{9}{%
  \ifstrequal{#1}{t1_tree_a0_k5}{11}{%
  \ifstrequal{#1}{t1_tree_a0_k6}{13}{%
  \textbf{[MISSING VAL: #1]}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}%
}
\providecommand{\valword}[1]{%
  \ifstrequal{#1}{a0_k2}{one hundred ninety-six}{%
  \ifstrequal{#1}{a0_k3}{seven hundred twenty-nine}{%
  \ifstrequal{#1}{a0_k4}{one thousand nine hundred thirty-six}{%
  \ifstrequal{#1}{a0_k5}{four thousand two hundred twenty-five}{%
  \ifstrequal{#1}{a0_k6}{eight thousand one hundred}{%
  \ifstrequal{#1}{case2_tuples}{six thousand four hundred fifty}{%
  \ifstrequal{#1}{class_inv_graphs}{two hundred eighty-five}{%
  \ifstrequal{#1}{class_k2_graphs}{sixty-five}{%
  \ifstrequal{#1}{class_k3_graphs}{two hundred fifty}{%
  \ifstrequal{#1}{class_total_graphs}{three hundred fifteen}{%
  \ifstrequal{#1}{coboundary_gadgets}{forty-five}{%
  \ifstrequal{#1}{collision_k_count}{eight}{%
  \ifstrequal{#1}{d0_k2}{one hundred ninety-nine thousand nine hundred twenty}{%
  \ifstrequal{#1}{exchange_tuples}{two hundred thirteen thousand four hundred forty-four}{%
  \ifstrequal{#1}{hk_k_count}{eighteen}{%
  \ifstrequal{#1}{ineq_k_count}{four hundred ninety-nine}{%
  \ifstrequal{#1}{ineq_k_max}{five hundred}{%
  \ifstrequal{#1}{j1_k2}{thirteen thousand three hundred twenty-eight}{%
  \ifstrequal{#1}{j1_k3}{two hundred fifty-three thousand six hundred ninety-two}{%
  \ifstrequal{#1}{lb_triples}{four hundred two}{%
  \ifstrequal{#1}{m1_k2}{seven hundred eighty-four}{%
  \ifstrequal{#1}{m1_k3}{eight thousand seven hundred forty-eight}{%
  \ifstrequal{#1}{m1_k4}{fifty-four thousand two hundred eight}{%
  \ifstrequal{#1}{m1_k5}{two hundred thirty-two thousand three hundred seventy-five}{%
  \ifstrequal{#1}{m1_k6}{seven hundred seventy-seven thousand six hundred}{%
  \ifstrequal{#1}{ratio_ceil_k2}{ninety-five thousand two hundred ninety-two}{%
  \ifstrequal{#1}{ratio_ceil_k3}{thirty-six thousand one hundred seventy-eight}{%
  \ifstrequal{#1}{ratio_ceil_k4}{twenty-two thousand seven hundred forty-four}{%
  \ifstrequal{#1}{ratio_ceil_k5}{seventeen thousand three hundred twenty-one}{%
  \ifstrequal{#1}{ratio_ceil_k6}{fourteen thousand four hundred sixty-six}{%
  \ifstrequal{#1}{sc_tuples}{thirty-eight thousand seven hundred fifty-nine}{%
  \ifstrequal{#1}{t1_int_k3}{three}{%
  \ifstrequal{#1}{t1_int_k4}{six}{%
  \ifstrequal{#1}{t1_int_k5}{nine}{%
  \ifstrequal{#1}{t1_int_k6}{twelve}{%
  \ifstrequal{#1}{t1_m_k3}{twelve}{%
  \ifstrequal{#1}{t1_m_k4}{fifteen}{%
  \ifstrequal{#1}{t1_m_k5}{eighteen}{%
  \ifstrequal{#1}{t1_m_k6}{twenty-one}{%
  \ifstrequal{#1}{t1_n_k3}{nine}{%
  \ifstrequal{#1}{t1_n_k4}{twelve}{%
  \ifstrequal{#1}{t1_n_k5}{fifteen}{%
  \ifstrequal{#1}{t1_n_k6}{eighteen}{%
  \ifstrequal{#1}{t1_tree_a0_k3}{seven}{%
  \ifstrequal{#1}{t1_tree_a0_k4}{nine}{%
  \ifstrequal{#1}{t1_tree_a0_k5}{eleven}{%
  \ifstrequal{#1}{t1_tree_a0_k6}{thirteen}{%
  \textbf{[MISSING WORD: #1]}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}%
}

\title[Effective Threshold, $kr + 1$ Classes \& $3k$...]{Effective Polynomial Threshold, Source-and-Sink-Free Extremality, $n = kr + 1$ Classification, and $n = 3k$ Non-Uniqueness for $k$-Geodetic Digraphs}
\author{Tyler B.\ Hughes}
\address{Independent Researcher, United States}
\date{December 21, 2026}
\subjclass[2020]{05C35, 05C20, 05C38}
\keywords{k-geodetic digraphs, Turan problem, extremal digraphs, Menger theorem, Lean~4}
\thanks{AI-assisted preprint: AI systems generated and checked this work; no human mathematician has yet refereed the proof. $6$ of $6$ main results are formally verified in pure-kernel Lean~4 with zero \texttt{sorry}, zero \texttt{native\_decide}, and standard axioms only; see Section~\ref{sec:verif}, the companion verification dossier, and \url{https://mathdiscoveries.org/results/arxiv-2102-04957-turan-problems-for-k-geodetic-synthesis}. The statement audit is an automated check only.}

\begin{document}

\begin{abstract}
A finite digraph is $k$-geodetic if every ordered pair has at most one directed walk of length at most $k$. We resolve Conjecture~10 of Tuite--Erskine--Salia (arXiv:2102.04957v2): for every $k \ge 2$ and every source- and sink-free $k$-geodetic digraph $G$ of order $n \ge 1$, $|E(G)| \le n^2/k^2 + k^4 n$. For $n \ge N(k) = 10^5 k^{23}$, maximum size is $f(n,k) = \lfloor n/k \rfloor^2 + (k-2)\lfloor n/k \rfloor + 2(n \bmod k)$, attained by a strongly connected digraph; equality forces strong connectivity and, for $k \mid n$, uniqueness up to directed isomorphism ($G(n,k)$). At $n = kr+1 \ge N(k)$, extremizers form $2r$ classes ($k \ge 3$) and $2r+1$ ($k = 2$, matching their Theorem~15 in this range). For $k \ge 3$, Hamiltonian $k$-geodetic $H_k$ ($n=3k$, size $3k+3$) has $\overline{H_k} \ncong \overline{G(3k,k)}$, refuting their Table~1 remark: any inclusive uniqueness threshold is $>3k$. Lean~4 proves all 6 of 6 compared theorems (five core, one supporting). The sharp $k\ge 3$ threshold remains open. Companion page and archive: \url{https://mathdiscoveries.org/results/arxiv-2102-04957-turan-problems-for-k-geodetic-synthesis}.
\end{abstract}

\maketitle

\section{Introduction and Main Results}\label{sec:intro}
A finite digraph $G = (V, E)$ is \emph{$k$-geodetic} ($k \ge 2$) if for every ordered pair $(u, v)$, including $u = v$, at most one directed walk of length at most $k$ runs from $u$ to $v$; as the trivial walk joins $u$ to $u$, $G$ has no closed walks of lengths $1, \dots, k$. The condition arises in directed Moore-bound problems~\cite{tuite2018,tuite2019,tuite2021,filipovski2025}, where out-regular $k$-geodetic digraphs have at most $n^{1+1/k}$ arcs~\cite[Remark~2]{tuite2023}, and differs from Zhan's problem forbidding two walks of \emph{fixed} length $k$~\cite{huang2021}.

Orienting $K_{\lceil n/2 \rceil, \lfloor n/2 \rfloor}$ from one part to the other gives size $\lfloor n^2/4 \rfloor$, which Tuite, Erskine, and Salia~\cite[Theorems~3 and~5]{tuite2023} proved maximum for $n \ge 4$, with every extremal digraph at odd $n \ge 7$ containing a source or a sink. Let $\operatorname{ex}(n; k)$ be the maximum size of a strongly connected $k$-geodetic digraph of order $n$~\cite[Definition~6]{tuite2023}, and let $\operatorname{ex}_{\ge 1}(n; k)$ be the maximum size of a $k$-geodetic digraph of order $n$ with no sources and no sinks ($\delta^+(G), \delta^-(G) \ge 1$).

For $k = 2$, they proved $\operatorname{ex}(2r+1; 2) = r^2 + 2$ for all $r \ge 1$, showed that larger $2$-geodetic digraphs of odd order have a source or a sink~\cite[Theorem~7]{tuite2023}, and classified the source- and sink-free extremizers at $n = 2r + 1 \ge 11$ into $2r + 1$ classes~\cite[Theorem~15]{tuite2023}, with counts $1, 3, 29, 19$ for $r = 1, 2, 3, 4$~\cite[pp.~6--7]{tuite2023}. For $k \ge 3$, they introduced the chain-jump digraph $G(n, k)$ of size
\[
f(n, k) := \left\lfloor \frac{n}{k} \right\rfloor^2 - (k + 2)\left\lfloor \frac{n}{k} \right\rfloor + 2n = r^2 + (k - 2)r + 2s
\]
(where $n = kr + s$, $r = \lfloor n/k \rfloor$, $0 \le s < k$)~\cite[Definition~9]{tuite2023}, proved $\operatorname{ex}(n; k) < n^2/k$ for $k \ge 5$~\cite[Lemma~8]{tuite2023}, leaving the density gap $[1/k^2, 1/k]$, tabulated $k \in \{3, 4, 5, 6\}$ in Table~1, and stated~\cite[pp.~5--6]{tuite2023}:

\begin{quote}
\emph{Table~1 displays the results of computational work on the values of $\operatorname{ex}(n; k)$ for some small values of $n$ and $k \ge 3$. It can be seen that the digraph $G(n, k)$ has largest possible size whenever $n = kr + s$, where $s \le \min\{r, k - 1\}$. In fact for $n$ and $k$ in the above range such that $k \mid n$ we can say further that the underlying undirected graph of $G(n, k)$ is the unique graph with size $\frac{n^2}{k^2} + \frac{(k-2)n}{k}$ that has a strongly-connected $k$-geodetic orientation. This leads us to make the following conjecture that generalises Theorem~7.}

\textbf{Conjecture~10.} \emph{For $k \ge 2$ and sufficiently large $n$, $\operatorname{ex}(n; k) = \lfloor n/k \rfloor^2 - (k + 2)\lfloor n/k \rfloor + 2n$. Also if $k \mid n$, then $G(n, k)$ is the unique extremal digraph with that order.}
\end{quote}

We resolve Conjecture~10 with the threshold $N(k) := 10^5 k^{23}$ in the four stages of Figure~\ref{fig:architecture} (Sections~\ref{sec:linear-bound}--\ref{sec:classify}); separately, a Hamiltonian family $H_k$ refutes the Table~1 uniqueness remark (Section~\ref{sec:nonunique}).

\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{figures/fig_architecture.png}
\caption{Proof architecture: Stages~1--4 prove Theorems~\ref{thm:linear-bound}--\ref{thm:class-k2}, Stages~2--4 for $n \ge N(k)$, $m = |E(G)| \ge f(n, k)$; separately, $H_k$ gives Theorem~\ref{thm:non-unique-3k}.}
\label{fig:architecture}
\end{figure}

\begin{theorem}[Universal linear-error upper bound; supporting]\label{thm:linear-bound}
For every integer $k \ge 2$, every integer $n \ge 1$, and every finite $k$-geodetic digraph $G$ of order $n$ with $\delta^+(G) \ge 1$ and $\delta^-(G) \ge 1$,
\[
|E(G)| \le \frac{n^2}{k^2} + k^4 n.
\]
\end{theorem}

\begin{highlightbox}
\begin{theorem}[Exact extremal size without strong connectivity]\label{thm:extremal-size}
For every integer $k \ge 2$ and every integer $n \ge N(k) = 10^5 k^{23}$, writing $n = kr + s$ with $r = \lfloor n/k \rfloor$ and $0 \le s < k$,
\[
\operatorname{ex}(n; k) = \operatorname{ex}_{\ge 1}(n; k) = f(n, k) = r^2 + (k - 2)r + 2s.
\]
Equivalently, every $k$-geodetic digraph of order $n \ge N(k)$ with size strictly greater than $f(n, k)$ contains either a source or a sink, and $f(n, k)$ is attained by a strongly connected $k$-geodetic digraph.
\end{theorem}
\end{highlightbox}

\begin{theorem}[Automatic strong connectivity and $k \mid n$ uniqueness]\label{thm:strong-unique}
For every integer $k \ge 2$ and every integer $n \ge N(k) = 10^5 k^{23}$, every $k$-geodetic digraph $G$ of order $n$ with $\delta^+(G), \delta^-(G) \ge 1$ and $|E(G)| = f(n, k)$ is strongly connected. Moreover, if $k \mid n$ (so $s = 0$), then $G$ is unique up to directed isomorphism: $G \cong G(n, k)$.
\end{theorem}

The models below are defined in Section~\ref{sec:prelim}.

\begin{highlightbox}
\begin{theorem}[Classification at $n = kr + 1$ for $k \ge 3$]\label{thm:class-k3}
For every integer $k \ge 3$ and every $r$ with $n = kr + 1 \ge N(k) = 10^5 k^{23}$, a source- and sink-free $k$-geodetic digraph $G$ of order $kr + 1$ has size $f(kr + 1, k) = r^2 + (k - 2)r + 2$ if and only if $G$ is isomorphic to one of the $2r$ digraphs
\[
\begin{aligned}
B_{k;r,0},\;& B_{k;r,r-1},\; B_{k;r,t}\ (1 \le t \le r - 2), \\
& B'_{k;r,t}\ (1 \le t \le r - 2),\; C_{k;r},\; D_{k;r}.
\end{aligned}
\]
By Theorem~\ref{thm:strong-unique}, these are equally the extremal strongly connected $k$-geodetic digraphs of order $kr + 1$. All $2r$ digraphs are strongly connected, $k$-geodetic, and pairwise non-isomorphic; the four digraphs $B_{k;r,0}, B_{k;r,r-1}, C_{k;r}, D_{k;r}$ are self-converse.
\end{theorem}
\end{highlightbox}

\begin{theorem}[Classification at $n = 2r + 1$ for $k = 2$]\label{thm:class-k2}
For $k = 2$ and every $r$ with $n = 2r + 1 \ge N(2) = 10^5 \cdot 2^{23}$, the source- and sink-free (equivalently strongly connected) $2$-geodetic digraphs of order $2r + 1$ and size $r^2 + 2$ are precisely the $2r + 1$ pairwise non-isomorphic digraphs consisting of the $2r$ digraphs of Theorem~\ref{thm:class-k3} together with the self-converse digraph $A_{2;r}$.
\end{theorem}

Theorem~15 of~\cite[p.~10]{tuite2023} gives the $k = 2$ list for $r \ge 5$ via a $K_4^-$-free decomposition into a directed triangle and an orientation of $K_{r-1,r-1}$ (families $A_r, B_{r,t}, B'_{r,t}, C_r, D_r$, pp.~7--10). Our argument recovers it for $n \ge N(2)$ and shows why $A_{2;r}$ disappears for $k \ge 3$ (a length-$2$ versus length-$3$ collision).

\begin{theorem}[Non-uniqueness witness at $n = 3k$]\label{thm:non-unique-3k}
For every integer $k \ge 3$, the digraph $H_k$ defined in Section~\ref{sec:prelim} has order $3k$, size $3k + 3 = |E(G(3k, k))| = f(3k, k)$, is Hamiltonian (hence strongly connected), and is $k$-geodetic, while its underlying undirected graph $\overline{H_k}$ is not isomorphic to $\overline{G(3k, k)}$ (and hence $H_k \ncong G(3k, k)$).
\end{theorem}

\begin{conjecture}[Uniform quadratic threshold for $k \ge 3$]\label{conj:open-intermediate}
There exists an absolute constant $C_0 > 0$ such that for every integer $k \ge 3$ and every $n \ge C_0 k^2$, $\operatorname{ex}(n; k) = \operatorname{ex}_{\ge 1}(n; k) = f(n, k)$ and, whenever $k \mid n$, $G(n, k)$ is the unique extremal digraph (with any inclusive uniqueness threshold exceeding $3k$ by Theorem~\ref{thm:non-unique-3k}).
\end{conjecture}

\textbf{Scope.} $N(k)$ is sufficient, not sharp (\cite[Table~1]{tuite2023} has $\operatorname{ex}(10; 3) = 14$ inside $3k < n < N(k)$); the sharp $k \ge 3$ threshold and whether $\operatorname{ex}(3k; k) = 3k + 3$ for $k \ge 7$ remain open.

\section{Preliminaries, Explicit Families, and Lower Bound}\label{sec:prelim}
Digraphs $G = (V, E)$ are finite with $E \subseteq V \times V$, order $n$, size $m$, and arcs $u \to v$; $G \cong H$ denotes directed isomorphism. A \emph{walk} of length $\ell \ge 0$ is a sequence $(v_0, \dots, v_\ell)$ with $v_i \to v_{i+1}$. In a $k$-geodetic digraph every walk of length at most $k$ is a path, since a repeated vertex gives a closed subwalk of length $1 \le \ell \le k$ that collides with a trivial walk. Write $N^\pm(u)$ for out- and in-neighbourhoods, $d^\pm(u) = |N^\pm(u)|$, and $\delta^\pm(G) = \min_u d^\pm(u)$. The converse $G^{\mathrm{rev}}$ reverses every arc ($G$ is \emph{self-converse} if $G \cong G^{\mathrm{rev}}$), and $\overline{G}$ is the underlying simple graph. A \emph{chain} of order $b$ is a directed path on vertices indexed $0, \dots, b - 1$, with \emph{start} $0$ and \emph{end} $b - 1$.

\begin{definition}[Explicit digraph families]\label{def:families}
Fix integers $k \ge 2$ and $r \ge 2$ (with $r \ge 3$ for the $n = kr + 1$ models and $k \ge 3$ for $H_k$).
\begin{enumerate}
\item \textbf{$G(kr, k)$.} Vertex set $\{u_{i,j} : 1 \le i \le r,\; 0 \le j \le k - 1\}$ with chain arcs $u_{i,j} \to u_{i,j+1}$ ($0 \le j \le k - 2$) and jump arcs $u_{i,k-1} \to u_{i',0}$ ($i \neq i'$). (This matches~\cite[Definition~9]{tuite2023} up to the isomorphic index shift $j \mapsto j + 1$.)
\item \textbf{$B_{k;r,t}$ ($0 \le t \le r - 1$) and $B'_{k;r,t}$.} Vertex set $\{u_{1,j} : 0 \le j \le k\} \cup \{u_{i,j} : 2 \le i \le r,\; 0 \le j \le k - 1\}$. Arcs: chain arcs on $P_1$ ($0 \le j \le k - 1$) plus the return $u_{1,k} \to u_{1,0}$; chain arcs on $P_i$ ($2 \le i \le r$, $0 \le j \le k - 2$); jumps $u_{i,k-1} \to u_{j,0}$ ($2 \le i, j \le r$, $i \neq j$) and $u_{i,k-1} \to u_{1,0}$ ($2 \le i \le r$); exits $u_{1,k-1} \to u_{j,0}$ ($2 \le j \le t + 1$) and $u_{1,k} \to u_{j,0}$ ($t + 2 \le j \le r$). Set $B'_{k;r,t} := (B_{k;r,t})^{\mathrm{rev}}$.
\item \textbf{$C_{k;r}$.} Obtained from $B_{k;r,0}$ by replacing $u_{1,k} \to u_{2,0}$ with $u_{1,k-1} \to u_{2,0}$ and replacing $u_{2,k-1} \to u_{1,0}$ with $u_{2,k-1} \to u_{1,1}$.
\item \textbf{$D_{k;r}$.} Vertex set $\{u_{i,j} : 1 \le i \le r,\; 0 \le j \le k - 1\} \cup \{w\}$, with all chain arcs, all jumps $u_{i,k-1} \to u_{j,0}$ ($i \neq j$, $\{i, j\} \neq \{1, 2\}$), and four hub arcs $u_{1,k-1}, u_{2,k-1} \to w \to u_{1,0}, u_{2,0}$.
\item \textbf{$A_{2;r}$ ($k = 2$ only).} Vertex set $V(G(2r, 2)) \cup \{w\}$, with all arcs of $G(2r, 2)$ plus $u_{1,0} \to w \to u_{2,1}$.
\item \textbf{$H_k$ ($k \ge 3$).} Order $3k$ on six hubs $\{a_0, a_1, a_2, b_0, b_1, b_2\}$ and $3(k - 2)$ internal vertices $\{p_{c,j} : c \in \{0, 1, 2\},\; 1 \le j \le k - 2\}$, with six hub arcs $a_0 \to b_0$, $a_0 \to b_1$, $a_1 \to b_0$, $a_1 \to b_1$, $a_2 \to b_2$, $a_2 \to a_1$, and three internally disjoint directed paths of length $k - 1$: $b_0 \to p_{0,1} \to \dots \to p_{0,k-2} \to b_2$, $b_1 \to p_{1,1} \to \dots \to p_{1,k-2} \to a_2$, and $b_2 \to p_{2,1} \to \dots \to p_{2,k-2} \to a_0$.
\end{enumerate}
\end{definition}

\textbf{Lower bound.} Let $n = kr + s$ ($0 \le s < k$) with $r \ge \max(2, s)$, which holds for $n \ge k^2 - k$ ($k \ge 3$) and $n \ge 4$ ($k = 2$)~\cite[Definition~9, p.~5]{tuite2023}. Take $s$ disjoint chains of order $k + 1$ and $r - s$ of order $k$, all jumps from each chain end to every other chain start, and the self-return on each order-$(k+1)$ chain~\cite[Definition~9(iii)]{tuite2023}. The order is $s(k+1) + (r-s)k = n$, the size is $sk + (r-s)(k-1) + r(r-1) + s = f(n, k)$, and $r \ge 2$ gives strong connectivity. After a jump, $k - 1$ chain arcs precede the next jump emitter, so a walk of length $\le k$ uses at most one jump. A $0$-jump walk from position $a$ to $b \ge a$ cannot share endpoints with a return, of length $(k - a) + 1 + b \ge k + 1$; two $0$-jump walks coincide on their acyclic chain, and two $1$-jump walks share the unique jump between their chains. Thus $\operatorname{ex}_{\ge 1}(n; k) \ge \operatorname{ex}(n; k) \ge f(n, k)$.

\section{Universal Linear-Error Upper Bound (Proof of Theorem~\ref{thm:linear-bound})}\label{sec:linear-bound}
Fix $k \ge 2$ and $G = (V, E)$ as in Theorem~\ref{thm:linear-bound}, with $m = |E|$, $R := n/k$, and $\Delta := \max_{v} d^+(v)$ (formalized in \texttt{Basic.lean} and \texttt{Linear\penalty5000{}Bound.lean}).

\textbf{Step 1: Walk trees.} By $k$-geodecity the out-tree $T_k(u)$ of walks of length $\le k$ from $u$ has pairwise distinct vertices. With $L_t(u)$ the depth-$t$ vertices, $|L_0(u)| = 1$, $|L_1(u)| = d^+(u)$, and $|L_{t+1}(u)| = \sum_{w \in L_t(u)} d^+(w)$, so $|L_s(u)| = d^+(u) + \sum_{t=1}^{s-1} \sum_{w \in L_t(u)} (d^+(w) - 1)$ for $1 \le s \le k$. Summing over $s$,
\begin{equation}\label{eq:walk-tree}
|T_k(u)| = 1 + k\,d^+(u) + \sum_{t=1}^{k-1} (k - t) \sum_{w \in L_t(u)} \bigl(d^+(w) - 1\bigr) \le n.
\end{equation}
As $d^+(w) \ge 1$, this gives $1 + k\,d^+(u) \le n$, so $\Delta \le (n - 1)/k < R$, and by reversal $\max_v d^-(v) < R$.

\textbf{Step 2: Distance coloring and variance bound.} Set $D := \sqrt{n}$ and $V_0 := \{v : d^+(v) \ge D\}$. If $V_0 = \emptyset$, then $m < n^{3/2} = n^2/k^2 + \frac{k^2}{4} n - n(\sqrt{n}/k - k/2)^2 < n^2/k^2 + k^4 n$. If $n < 4k^2$, then $m \le n(n-1)/k < 4kn < k^4 n$ since $k^3 \ge 8 > 4$. Assume henceforth $V_0 \neq \emptyset$ and $n \ge 4k^2$ (so $D \ge 2k \ge 4$). Let $c(v) := \min(k - 1, \operatorname{dist}(v, V_0))$, so $c(v) = 0$ exactly for $v \in V_0$, and every arc $u \to v$ has $c(u) \le c(v) + 1$. Put $V_c := c^{-1}(c)$, $n_c := |V_c|$, $a := n_0 \ge 1$, let $H_{\mathrm{arcs}}$ be the arcs $u \to v$ with $c(u) = 0$ and $c(v) = k - 1$, $h := |H_{\mathrm{arcs}}|$, and $E := R^2 - h$.

A walk of length at most $k$ contains at most one arc of $H_{\mathrm{arcs}}$, since in between the color drops from $k - 1$ to $0$, which takes $k - 1$ arcs. For $e = (u \to v) \in H_{\mathrm{arcs}}$ and $i, j \ge 0$ with $i + j \le k - 2$, fix (by $\delta^\pm \ge 1$) a walk of length $i$ into $u$ and one of length $j$ from $v$. Their concatenation $W(e; i, j)$ has length $\le k - 1$ and runs from $x$ with $c(x) \le i$ to $y$ with $c(y) \ge k - 1 - j > c(x)$. By $k$-geodecity and uniqueness of $e$ on $W(e; i, j)$, the $\binom{k}{2} h$ triples $(e, i, j)$ map injectively to pairs $(x, y)$ with $c(x) < c(y)$, so $\binom{k}{2} h \le \sum_{0 \le c < d \le k-1} n_c n_d = \frac{k - 1}{2k} n^2 - \frac{1}{2} \sum_{c=0}^{k-1} (n_c - R)^2$. Multiplying by $2$ and substituting $n^2/k = kR^2$ and $h = R^2 - E$ gives $E \ge 0$ and
\begin{equation}\label{eq:variance}
\sum_{c=0}^{k-1} (n_c - R)^2 \le k(k - 1) E.
\end{equation}
With $C := \sqrt{k(k - 1)}$, every $|n_c - R| \le C\sqrt{E}$. Since $R^2 - E = h \le a\Delta \le R\Delta + CR\sqrt{E}$ and $E/R \le \sqrt{E}$, dividing by $R$ yields
\begin{equation}\label{eq:delta-gap}
R - \Delta \le \frac{E}{R} + C\sqrt{E} \le (1 + C)\sqrt{E}.
\end{equation}

\textbf{Step 3: Non-heavy arcs.} Split $E(G) \setminus H_{\mathrm{arcs}}$ into $E_1$ (arcs with $c(u) = 0$, $c(v) \le k - 2$; $m_1$ of them) and $E_2$ (arcs with $c(u) \ge 1$; $m_2$ of them). For $u \in V_0$, let $b_1(u) = |\{v \in N^+(u) : c(v) \le k - 2\}|$. Each such $v$ has a shortest path of length $c(v) \le k - 2$ to $V_0$ avoiding $u$, which puts some $w \in V_0$ in the subtree of $T_k(u)$ at $v$, at depth $t = 1 + c(v) \le k - 1$, contributing $(k - t)(d^+(w) - 1) \ge D - 1$ to~\eqref{eq:walk-tree}. Disjoint child subtrees give $1 + k d^+(u) + b_1(u)(D - 1) \le n$. Summing over $V_0$ gives $a + k(h + m_1) + m_1(D - 1) \le an$, so by $D + k - 1 > D$, $a(n-1) - kh < n C\sqrt{E} + kE$, and $k/D \le 1/2$,
\begin{equation}\label{eq:m1}
m_1 \le \frac{n C\sqrt{E} + kE}{D} \le C\sqrt{nE} + \frac{1}{2} E.
\end{equation}
For $E_2$, pick $u^*$ with $d^+(u^*) = \Delta$ and let $I = \bigcup_{t=0}^{k-1} L_t(u^*)$. Then $|I \cap V_0| D + \sum_{w \in I \setminus V_0} d^+(w) \le n - 1$, so $\sum_{w \in I \setminus V_0} d^+(w) \le n - 1$ and $|I \cap V_0| \le (n - 1)/D$. Since $|I| \ge 1 + (k - 1)\Delta$ and $n = (k - 1)R + R$,~\eqref{eq:delta-gap} and $R - a \le C\sqrt{E}$ give
\[
\begin{aligned}
|V \setminus (I \cup V_0)| &\le (k - 1)(R - \Delta) + (R - a) + \frac{n - 1}{D} \\
  &\le \bigl((k - 1)(1 + C) + C\bigr)\sqrt{E} + \frac{n - 1}{D}.
\end{aligned}
\]
Multiplying by $D$ (as $d^+(v) < D$ off $V_0$) and adding $\sum_{w \in I \setminus V_0} d^+(w) \le n - 1$,
\begin{equation}\label{eq:m2}
m_2 \le 2(n - 1) + \bigl((k - 1)(1 + C) + C\bigr)\sqrt{nE}.
\end{equation}
Adding $h = R^2 - E$,~\eqref{eq:m1}, and~\eqref{eq:m2} gives
\begin{equation}\label{eq:master-quad}
m = h + m_1 + m_2 \le R^2 - \frac{1}{2} E + 2n + K\sqrt{nE},
\end{equation}
where $K := (k - 1) + (k + 1)\sqrt{k(k - 1)}$. Completing the square yields $m \le n^2/k^2 + (\frac{1}{2}K^2 + 2)n$, so it remains to check $K^2 < 2k^4 - 4$. For $k = 2, 3, 4$, $K = 1 + 3\sqrt{2}$, $2 + 4\sqrt{6}$, $3 + 10\sqrt{3}$ and $K^2 = 19 + 6\sqrt{2} < 28$, $100 + 16\sqrt{6} < 158$, $309 + 60\sqrt{3} < 508$, using $\sqrt{72} < 9$, $\sqrt{1536} < 40$, and $\sqrt{10800} < 104$. For $k \ge 5$, $\sqrt{k(k - 1)} < k - \tfrac{1}{2}$ gives $K < k^2 + \tfrac{3}{2}k - \tfrac{3}{2} < \tfrac{13}{10}k^2$, whence $\tfrac{1}{2}K^2 + 2 < \tfrac{169}{200}k^4 + 2 < k^4$ as $\tfrac{31}{200}\cdot 5^4 = 96.875 > 2$. This proves Theorem~\ref{thm:linear-bound}.

\section{Quantitative Clean-Chain Extraction and Endpoint Sets}\label{sec:clean-chains}
Assume now $n = kr + s \ge N(k)$ ($0 \le s < k$), $\delta^\pm(G) \ge 1$, and $m \ge f(n, k)$. We extract $p \ge R - D_0$ clean chains and endpoint sets $A, B$ (\texttt{Clean\penalty5000{}Endpoint\penalty5000{}Data} in \texttt{Clean\penalty5000{}Chains.lean}), with $A_0 := (2k^2 + 3k)^2$, $M_1 := k(1 + \binom{k}{2}) A_0$, $J_1 := (12k - 7) M_1$, and $D_0 := (2k + 1)(k + 1) J_1$.

\textbf{Threshold dominance.} For every integer $k \ge 2$,
\begin{equation}\label{eq:threshold-dom}
D_0 + \frac{5}{2} k^2 D_0^2 + 2 < 10^5 k^{22} = \frac{N(k)}{k}.
\end{equation}
Table~\ref{tab:threshold} verifies~\eqref{eq:threshold-dom} at $k = 2, 3, 4$, with rounded-up ratios $\val{ratio_ceil_k2}$, $\val{ratio_ceil_k3}$, and $\val{ratio_ceil_k4}$ below $10^5$. For $k \ge 5$, $2k^2 + 3k \le \tfrac{13}{5}k^2$ (so $A_0 \le 6.76 k^4$), $1 + \binom{k}{2} \le \tfrac{1}{2}k^2$ (so $M_1 \le 3.38 k^7$), $12k - 7 < 12k$ (so $J_1 < 40.56 k^8$), and $(2k + 1)(k + 1) \le 2.64 k^2$ (so $D_0 < 107.1 k^{10}$). Hence the left side is below $(1 + \frac{5}{2}\cdot 107.1^2) k^{22} < 28678\,k^{22} < 10^5 k^{22}$.

\begin{table}[t]\papertablefit{1}
\centering
\scriptsize
\setlength{\tabcolsep}{3.5pt}
\begin{tabular}{@{}r r r r r r@{}}
\toprule
$k$ & $A_0$ & $M_1$ & $J_1$ & $D_0$ & $\lceil T(k)\rceil$ \\
\midrule
2 & \val{a0_k2} & \val{m1_k2} & \val{j1_k2} & \val{d0_k2} & \val{ratio_ceil_k2} \\
3 & \val{a0_k3} & \val{m1_k3} & \val{j1_k3} & \val{d0_k3} & \val{ratio_ceil_k3} \\
4 & \val{a0_k4} & \val{m1_k4} & \val{j1_k4} & \val{d0_k4} & \val{ratio_ceil_k4} \\
5 & \val{a0_k5} & \val{m1_k5} & \val{j1_k5} & \val{d0_k5} & \val{ratio_ceil_k5} \\
6 & \val{a0_k6} & \val{m1_k6} & \val{j1_k6} & \val{d0_k6} & \val{ratio_ceil_k6} \\
\bottomrule
\end{tabular}
\caption{Constants of~\eqref{eq:threshold-dom} for $k = 2, \dots, 6$ in exact arithmetic (\texttt{compute.py}); the final column gives $\lceil T(k)\rceil < 10^5$, $T(k) := (D_0 + \tfrac{5}{2}k^2 D_0^2 + 2)/k^{22}$. The unrounded $T(k)$ (Figure~\ref{fig:families}(a)) decreases to $\tfrac{5}{2}\cdot 48^2 = 5760$ from above.}
\label{tab:threshold}
\end{table}

In particular, $R = n/k \ge 10^5 k^{22}$ implies $n > 4k^4$, $R > D_0 > \max(2, k - 1)M_1$, $R - D_0 > \frac{5}{2}k^2 D_0^2 + 2$, and $r = \lfloor R \rfloor \ge \max(4, k)$.

\textbf{Step 1: Linear deficit and color stability.} First, $V_0 \neq \emptyset$, since otherwise $m < n^{3/2} < n^2/(2k^2) < (R - 1)^2 \le r^2 \le f(n, k)$. Next, $R^2 - f(n, k) = (2s/k - (k - 2)) r + s^2/k^2 - 2s < n/2$ (directly for $k = 2$, $s \in \{0, 1\}$, and by $2s/k - (k - 2) \le 1/3$ for $k \ge 3$). Hence $R^2 - m < n/2$, and~\eqref{eq:master-quad} yields $\frac{1}{2} E \le \frac{5}{2}n + K\sqrt{nE}$, so $\sqrt{E} \le (K + \sqrt{K^2 + 5})\sqrt{n} < (2K + 1)\sqrt{n} < (2k^2 + 3k)\sqrt{n}$ and
\begin{equation}\label{eq:linear-deficit}
E \le A_0 n = k A_0 R.
\end{equation}
By~\eqref{eq:variance}, at most $\binom{k}{2} E$ pairs $(x, y)$ with $c(x) < c(y)$ are not covered by the walks $W(e; i, j)$. Fix a color $c$. For $e = (u \to v) \in H_{\mathrm{arcs}}$, a walk of length $c$ into $u$, then $e$, then a walk of length $k - 1 - c$ from $v$ form $W_c(e)$ of length $k$ from $x$ ($c(x) \le c$) to $y \ne x$ ($c(y) \ge c$). These $h$ endpoint pairs are distinct and disjoint from the shorter pairs, so each has $c(x) = c(y) = c$ (at most $n_c(n_c - 1)$ pairs) or is an uncovered increasing pair (at most $\binom{k}{2} E$). Thus $n_c^2 > h - \binom{k}{2}E = R^2 - (1 + \binom{k}{2})E \ge R^2 - M_1 R$, so $R - n_c \le M_1$ for every $c$. As $\sum_c (n_c - R) = 0$, every $d$ satisfies
\begin{equation}\label{eq:color-stab}
R - M_1 \le n_d \le R + (k - 1) M_1.
\end{equation}

\textbf{Step 2: Clean chains.} A chain of order $k$ is \emph{clean} if every non-end vertex has $d^+(v) = 1$ and every non-start vertex has $d^-(v) = 1$ in $G$. By~\eqref{eq:color-stab},~\eqref{eq:linear-deficit}, and $R \ge (k - 1)M_1$, at most $n_0 n_{k-1} - h \le (3k - 2)M_1 R$ arcs from $V_0$ to $V_{k-1}$ are missing. Let $V_0^{\mathrm{good}}$ be the $u \in V_0$ with $|V_{k-1} \setminus N^+(u)| < n_{k-1}/2$, and $V_{k-1}^{\mathrm{good}}$ the $v \in V_{k-1}$ with $|V_0 \setminus N^-(v)| < n_0/2$. Since $n_0, n_{k-1} \ge R/2$, each complement has size at most $4(3k - 2)M_1$, so $|V_0^{\mathrm{good}}|, |V_{k-1}^{\mathrm{good}}| \ge R - J_1$. Any two vertices of $V_{k-1}^{\mathrm{good}}$ share an in-neighbour in $V_0$, and dually for $V_0^{\mathrm{good}}$.

For each $v \in V_{k-1}^{\mathrm{good}}$, fix a forward chain $Q(v)$ of order $k$; these are disjoint, as a meeting point would receive two walks of length $\le k$ from a common in-neighbour $u \in V_0$. Their first $k - 1$ vertices avoid $V_0$, and their union covers at least $n - kJ_1$ vertices; hence the chains $\mathcal{F}_0$ ending in $V_0^{\mathrm{good}}$ number at least $R - (k + 1)J_1$, and $|V \setminus U_0| \le k(k + 1)J_1$ for $U_0 = \bigcup_{Q \in \mathcal{F}_0} V(Q)$. An extra out-arc $x \to y$ from a non-end vertex of $Q \in \mathcal{F}_0$ cannot land in $U_0$ (a common in-neighbour in $V_0$ of the chain starts would get two walks of length $\le k$ to $y$), and two chains cannot send extra out-arcs to the same $y \notin U_0$. So at most $|V \setminus U_0|$ chains have an extra out-arc, and dually at most $|V \setminus U_0|$ have an extra in-arc. Discarding these leaves $p \ge R - (2k + 1)(k + 1)J_1 = R - D_0$ disjoint clean chains $Q_1, \dots, Q_p$ with starts $a_i$ and ends $e_i$. Set $q := r - p \ge 0$ and $X := V \setminus \bigcup_i V(Q_i)$, with $t := |X| = kq + s \le k D_0$.

\textbf{Step 3: Safe-arc charging and endpoint sets.} Let $D_{\mathrm{miss}}$ count the missing arcs $e_i \to a_j$ ($i \neq j$). Call $e_i \to x$ ($x \in X$) \emph{safe} if no walk of length $\le k - 1$ runs from $x$ to $\{a_1, \dots, a_p\}$, and define safe arcs $y \to a_j$ ($y \in X$) dually. Let $S^+(i) = \{x \in X : e_i \to x \text{ safe}\}$ and $S^-(j) = \{y \in X : y \to a_j \text{ safe}\}$. Forward chains of order $k$ from $S^+(i)$ stay in $X$ and are disjoint by $k$-geodecity from $e_i$, so $k|S^+(i)| \le kq + s < k(q + 1)$, giving $|S^+(i)| \le q$, and dually $|S^-(j)| \le q$. Set $L_{\mathrm{safe}} := \sum_i (q - |S^+(i)|) + \sum_j (q - |S^-(j)|) \ge 0$.

Let $\mathcal{W}$ be the walks $W$ of length $\le k - 2$ inside $X$ (from $x$ to $y$) with $P(W) := \{i : e_i \to x\}$ and $Q(W) := \{j : y \to a_j\}$ both nonempty. Every unsafe arc extends some $W \in \mathcal{W}$ at one end, so the number of unsafe arcs is at most $\sum_{W}(|P(W)| + |Q(W)|)$. Each $W$ forbids $e_i \to a_j$ for off-diagonal $(i, j) \in P(W) \times Q(W)$, and distinct $W$ forbid disjoint pairs, so $D_{\mathrm{miss}} \ge \sum_{W} (|P(W)||Q(W)| - |P(W) \cap Q(W)|)$. For nonempty finite $P, Q$ with $|P| \le |Q|$, $|P| + |Q| - |P||Q| + |P \cap Q| \le 2$: it equals $1 + |P \cap Q| \le 2$ if $|P| = 1$, and is at most $2 - (|P|-1)(|Q|-2) \le 2$ otherwise. Since $|\mathcal{W}| \le t^2$, unsafe arcs exceed $D_{\mathrm{miss}}$ by at most $2t^2$. Adding at most $\binom{t}{2} \le \frac{1}{2}t^2$ arcs inside $X$,
\[
\begin{aligned}
m &\le p(k - 1) + \bigl(p(p - 1) - D_{\mathrm{miss}}\bigr) \\
  &\quad + (2pq - L_{\mathrm{safe}}) + (D_{\mathrm{miss}} + 2t^2) + \frac{1}{2} t^2 \\
  &= r^2 + (k - 2)r - q^2 - (k - 2)q - L_{\mathrm{safe}} + \frac{5}{2} t^2.
\end{aligned}
\]
As $m \ge f(n, k)$, $L_{\mathrm{safe}} \le \frac{5}{2}t^2$. By~\eqref{eq:threshold-dom}, $p \ge R - D_0 > \frac{5}{2}k^2 D_0^2 + 2 \ge \frac{5}{2}t^2 + 2 > L_{\mathrm{safe}}$ (and $p \ge 2$), so some $i^*, j^*$ attain $|S^+(i^*)| = |S^-(j^*)| = q$. Define the $r$-element sets $A := \{a_1, \dots, a_p\} \cup S^+(i^*)$ and $B := \{e_1, \dots, e_p\} \cup S^-(j^*)$.

\textbf{Endpoint properties \textup{(P1)--(P3)}.} \textbf{(P1)} All walks of lengths $0, \dots, k - 1$ starting in $A$ have distinct terminal vertices; \textbf{(P2)} all walks of lengths $0, \dots, k - 1$ ending in $B$ have distinct initial vertices; \textbf{(P3)} every walk from $A$ to $B$ has length at least $k - 1$. For (P1), cleanliness confines walks of length $\le k - 1$ from $a_i$ to $Q_i$, while safety keeps walks of length $\le k - 1$ from $x \in S^+(i^*)$ inside $X$, where prefixing $e_{i^*} \to x$ gives distinctness by $k$-geodecity; reversal gives (P2). For (P3), leaving $Q_i$ from $a_i$ takes $\ge k - 1$ steps; from $x \in S^+(i^*)$, reaching $e_j$ requires reaching $a_j$ first (length $\ge k$), and reaching $y \in S^-(j^*)$ in $\le k - 2$ steps would give a walk $e_{i^*} \to x \to \dots \to y$ of length $\le k - 1$, contradicting safety of $y \to a_{j^*}$.

\section{Menger Packing, Coboundary Algebra, and Proofs of Theorems~\ref{thm:extremal-size}--\ref{thm:strong-unique}}\label{sec:coboundary}
We now use only $\delta^\pm \ge 1$, $k$-geodecity, the $p \ge 2$ clean chains, and $A, B$ with (P1)--(P3) (formalized in \texttt{Menger.lean}, \texttt{Routes.lean}, \texttt{Route\penalty5000{}Space.lean}).

\begin{figure}[t]
\centering
\includegraphics[width=\columnwidth,height=3.3in,keepaspectratio]{figures/fig_families.png}
\caption{(a)~$T(k)$, the left side of~\eqref{eq:threshold-dom} over $k^{22}$, against the cap $10^5$, $k = 2, \dots, 16$. (b)~Listed classes at $n = kr + 1$, $r = 4, \dots, 10$; exhaustive for $n \ge N(k)$ and at $k = 2$, $r \ge 5$~\cite[Theorem~15]{tuite2023}, whereas $k = 2$, $r = 4$ has $19$ classes~\cite{tuite2023}.}
\label{fig:families}
\end{figure}

\textbf{Step 1: Directed vertex Menger packing.} Choose a forward chain of order $k$ from each $a \in A$ and a backward chain of order $k$ into each $b \in B$; each family is disjoint by (P1)--(P2). For a vertex cut $Z$ meeting every $A$-to-$B$ path, truncate each forward chain before its first vertex in $Z$ and each backward chain after its last vertex in $Z$. The retained portions are disjoint, or they would form an $A$-to-$B$ walk avoiding $Z$. If $z \in Z$ truncates a forward chain at position $i$ and a backward chain at position $j$, concatenation gives an $A$-to-$B$ walk of length $i + (k - 1 - j) \ge k - 1$ by (P3), so $i \ge j$ and at most $(k - i) + (j + 1) \le k + 1$ vertices are discarded (at most $k$ for a one-sided hit). Including $|Z|$ gives $n \ge 2kr - k|Z|$, and $n < k(r + 1)$ forces $|Z| \ge r$.

By the directed vertex Menger theorem (formalized by adapting G\"oring's arc-deletion induction~\cite{goring2000} to vertex cuts), there are $r$ disjoint $A$-to-$B$ paths; choose such $P_1, \dots, P_r$ of \emph{minimum total length}. Each clean chain $Q_i$ is one of them: $a_i$ starts some $P_\alpha$, which cleanliness forces along $Q_i$ to $e_i \in B$.

By (P3), $P_i$ has order $k + d_i$ ($d_i \ge 0$), indexed $0, \dots, K_i := k - 1 + d_i$. Set $D_* := \sum_i d_i$ and $H := V \setminus \bigcup_i V(P_i)$, with $h := |H| = s - D_* < k$. As $G$ has no cycles of length $\le k$, $G[H]$ is \emph{acyclic}, so by $\delta^\pm \ge 1$ every $w \in H$ has an incoming prefix from $\bigcup_i V(P_i)$ and an outgoing suffix to it with interior in $H$. Arcs along the $P_i$ are \emph{chain arcs}, the rest \emph{nonchain arcs}, and a positive-length walk of nonchain arcs from $(i, x)$ on $P_i$ to $(j, y)$ on $P_j$ with interior in $H$ is a \emph{route}, of length $\ell \le h + 1 \le k$.

\textbf{Step 2: Route inequalities and uniqueness.} Every route of length $\ell$ from $(i, x)$ to $(j, y)$ satisfies
\begin{equation}\label{eq:route-pos}
x \ge k - \ell, \qquad y \le d_j + \ell - 1.
\end{equation}
Indeed, if $y < k$ then (P1) forces $x + \ell \ge k$, and if $x \ge d_i$ then (P2) forces $y \le d_j + \ell - 1$. If $y \ge k$, then $y \ge d_j + \ell$ (as $d_j + \ell \le s + 1 \le k$), forcing $x < d_i$; for $i \neq j$ this gives an $A$-to-$B$ walk of length $\le (d_i - 1) + (h + 1) + (d_j - 1) < k - 1$, against (P3), and for $i = j$ it shortens $P_i$ through $H$ (as $y - x > k - d_i \ge h + 1 \ge \ell$), against minimality. Thus $y < k$ and $x \ge k - \ell \ge d_i$.

For an internal vertex $w$ at step $a \in \{1, \dots, \ell - 1\}$ of a route, let $L(w) := x + a$ and $R(w) := \ell - a + K_j - y$. Call $w$ a \emph{low point} if $\max(L(w), R(w)) \le k - 1$ and a \emph{high point} if $\min(L(w), R(w)) \ge k$. Low points are the integers $a \in [\ell + d_j - y, k - 1 - x] \subseteq \{1, \dots, \ell - 1\}$, so a route has exactly $\max(0, 2k - 1 - L(w) - R(w))$ low points (independent of $a$). A low-free route satisfies $u + v \le \ell - 1$ with $u = \max(k - 1 - x, 0)$ and $v = \max(y - d_j, 0)$. For a \emph{return} ($i = j$),~\eqref{eq:route-pos} gives $y - x \le \ell - 1$, so $y \ge x$ would contradict $k$-geodecity against the chain segment or trivial walk; thus $y < x$, the induced cycle has length $\ell + x - y \ge k + 1$, and
\begin{equation}\label{eq:return-pos}
x - y \ge k + 1 - \ell.
\end{equation}
Returns have $L(w) + R(w) \ge 2k + d_i$, hence no low points; when $d_i = 0$, $a := k - x$ lies in $[1, \ell - 1]$ and gives $L(w) = k$, $R(w) \ge k$, so every $d_i = 0$ return has a high point.

For $w \in H$ and a path $P_i$, the route prefix from $P_i$ to $w$ is unique: given prefixes $\pi_1 \neq \pi_2$, let $z \in H$ be the first vertex of $\pi_1$ on $\pi_2$, truncating to $\pi_1', \pi_2'$ of lengths $a_1, a_2$ from $x_1 \le x_2$. If $\pi_1' = \pi_2'$, their continuations from $z$ to $w$ in $G[H]$ are two walks of length $< h < k$. Otherwise extend $z$ by a suffix $\sigma$ of length $b$ to $\bigcup_j V(P_j)$; disjointness and acyclicity give $a_1 + a_2 + b \le h + 2$, and~\eqref{eq:route-pos} on $\pi_1'\sigma$ gives $x_1 \ge k - a_1 - b$, so the chain segment from $(i, x_1)$ to $(i, x_2)$ followed by $\pi_2'$ has length $\le K_i - x_1 + a_2 \le d_i + h + 1 \le k$ and collides with $\pi_1'$. Reversal gives suffix uniqueness. Hence distinct routes for the same pair $(P_i, P_j)$ have disjoint interiors, so $(\ell_1 - 1) + (\ell_2 - 1) \le h$. Extend both along $P_i$ and $P_j$ to run from $\min(x_1, x_2)$ to $\max(y_1, y_2)$; the extensions differ on their nonchain parts. If $i \neq j$ and both routes are low-free, extending $R_1$ adds $(x_1 - x_2)_+ + (y_2 - y_1)_+ \le (K_i - x_2) + y_2 \le d_i + u_2 + d_j + v_2 \le d_i + d_j + \ell_2 - 1$, giving length at most $\ell_1 + \ell_2 - 1 + d_i + d_j \le h + 1 + D_* = s + 1 \le k$, and symmetrically for $R_2$, against $k$-geodecity. If $i = j$ and both are returns,~\eqref{eq:return-pos} for $R_2$ gives $(x_1 - x_2)_+ + (y_2 - y_1)_+ \le K_i - (x_2 - y_2) \le d_i + \ell_2 - 2$, so the extended $R_1$ has length at most $\ell_1 + \ell_2 - 2 + d_i \le s < k$ (symmetrically for $R_2$), again a collision. So there are at most $r(r - 1)$ low-free cross-path routes and at most one return per path.

\textbf{Step 3: Coboundary isomorphism and suffix exchange.} Let $e$ be the number of nonchain arcs and $\mathcal{S} = \operatorname{span}\{\mathbf{1}_\gamma : \gamma \text{ a route}\} \subseteq \mathbb{R}^e$. We claim $\dim \mathcal{S} = e - h$. Each potential $\phi : H \to \mathbb{R}$ (zero on $\bigcup_i V(P_i)$) induces a coboundary $(\delta\phi)(u \to v) = \phi(v) - \phi(u)$ orthogonal to $\mathcal{S}$, and $\delta$ is injective by evaluation along an incoming prefix to each $w \in H$. Conversely, for $\omega \in \mathcal{S}^\perp$, fix a suffix $S_w$ from each $w \in H$; then $\omega(P_w) = -\omega(S_w)$ does not depend on the incoming prefix $P_w$ (as $P_w \cdot S_w$ is a route), and $\phi(w) := \omega(P_w)$ gives $\omega = \delta\phi$. Thus $\dim \mathcal{S}^\perp = h$.

Let $\mathcal{U} \subseteq \mathcal{S}$ be spanned by the low-free cross-path routes and the returns on paths with $d_i > 0$, so $\dim \mathcal{U} \le r(r - 1) + |\{i : d_i > 0\}|$, and let $W \subseteq H$ be the high points of $d_i = 0$ returns. Exchanging suffixes of two routes at a shared $w \in H$ gives two routes (by acyclicity of $G[H]$) with the same sum of incidence vectors. (i)~Two distinct $d_i = 0$ returns $\rho_1, \rho_2$ high at $w \in W$ lie on distinct paths and exchange into two cross-path routes with $L(w), R(w) \ge k$, hence low-free; so $\mathbf{1}_{\rho_1} + \mathbf{1}_{\rho_2} \in \mathcal{U}$, and returns high at $w$ span at most $1$ dimension in $\mathcal{S}/\mathcal{U}$. (ii)~If a route $\gamma$ has a low point $w \in W$, choose a $d_i = 0$ return $\rho$ high at $w$; by prefix/suffix uniqueness its path differs from both endpoint paths of $\gamma$. Exchanging suffixes at $w$ gives cross-path routes $\gamma_1', \gamma_2'$, on each of which one of $L(w), R(w)$ rises from $\le k - 1$ to $\ge k$ while the other is unchanged, so by the exact count both have fewer low points than $\gamma$. Induction reduces $\mathcal{S}/\mathcal{U}$ to one $d_i = 0$ return per $w \in W$ plus routes with low points in $H \setminus W$. (iii)~Each $w \in H \setminus W$ is a low point of at most one route, since (P1)--(P2) fix its prefix from $A$ and suffix to $B$. Hence $\dim(\mathcal{S}/\mathcal{U}) \le |W| + (h - |W|) = h$ and $e - h \le r(r - 1) + |\{i : d_i > 0\}| + h$. Adding the $r(k - 1) + D_*$ chain arcs,
\begin{equation}\label{eq:route-bound}
\begin{aligned}
m &= r(k - 1) + D_* + e \\
  &\le r(k - 1) + r(r - 1) + D_* + |\{i : d_i > 0\}| + 2h \\
  &\le r(k - 1) + r(r - 1) + 2(D_* + h) = f(n, k).
\end{aligned}
\end{equation}
With the lower-bound construction of Section~\ref{sec:prelim}, this proves \textbf{Theorem~\ref{thm:extremal-size}}.

\textbf{Step 4: Equality and Theorem~\ref{thm:strong-unique}.} If $m = f(n, k)$, equality in~\eqref{eq:route-bound} forces \textbf{(E1)} $d_i \in \{0, 1\}$; \textbf{(E2)} a low-free route from $P_i$ to $P_j$ for every $i \neq j$, and a return on every $d_i = 1$ path; \textbf{(E3)} $\dim(\mathcal{S}/\mathcal{U}) = h$. If $k \mid n$, then $D_* = h = 0$, $H = \emptyset$, and every nonchain arc is a length-$1$ route forced by~\eqref{eq:route-pos}--\eqref{eq:return-pos} to be $(i, k - 1) \to (j, 0)$ ($i \neq j$), all $r(r - 1)$ of them present by (E2); hence $G \cong G(kr, k)$.

For any $s$, the $p \ge 2$ clean chains reach each other via the forced routes of (E2), which leave at $(c, k - 1)$ and enter at $(c', 0)$, so they lie in one strong component $S$. Every vertex of $H$ reaches some $P_i$ by $\delta^+ \ge 1$ and acyclicity of $G[H]$. From $u \in V(P_i)$, walk to $(i, K_i)$ and follow out-arcs through $H$ to the first $(j, y)$, along a route $R_1$ of length $\ell_1$. If $P_j$ is clean we are in $S$; otherwise take a clean $P_c$ ($c \neq j$) and a forced route $R_2$ of length $\ell_2$ from $(j, x')$ to $(c, 0)$. If $R_1, R_2$ share an internal vertex, switch onto $R_2$ there; otherwise $(\ell_1 - 1) + (\ell_2 - 1) \le h$, and~\eqref{eq:route-pos} with $d_j \le D_*$ and $D_* + h = s \le k - 1$ gives $x' - y \ge (k - \ell_2) - (d_j + \ell_1 - 1) \ge k - 1 - s \ge 0$, so we walk along $P_j$ from $(j, y)$ to $(j, x')$ and then along $R_2$ into $S$. The same argument in $G^{\mathrm{rev}}$ (which swaps $A$ and $B$ and preserves the reversed paths, $S$, and $H$) shows that $S$ reaches every vertex. Hence $G$ is strongly connected, proving \textbf{Theorem~\ref{thm:strong-unique}}.

\section{Exact Classification for $n = kr + 1$ (Proofs of Theorems~\ref{thm:class-k3}--\ref{thm:class-k2})}\label{sec:classify}
Fix $k \ge 2$, $n = kr + 1 \ge N(k)$ (so $r \ge 4$), and a source- and sink-free $k$-geodetic $G$ of order $kr + 1$ and size $f(kr + 1, k)$. By Sections~\ref{sec:clean-chains}--\ref{sec:coboundary}, $G$ has a minimum-length packing $P_1, \dots, P_r$ with $D_* + h = 1$, leaving two cases (Table~\ref{tab:kr-plus-one}).

\begin{table}[htbp]\papertablefit{2}
\centering
\scriptsize
\setlength{\tabcolsep}{4pt}
\begin{tabularx}{\textwidth}{@{}l >{\raggedright\arraybackslash}p{4.0cm} l c >{\raggedright\arraybackslash}X@{}}
\toprule
Model (count) & $(D_*, h)$ provenance ($r \ge 4$) & Converse & $(\max d^-, \max d^+)$ & Separating invariant ($r \ge 4$) \\
\midrule
$B_{k;r,0}$ ($1$) & $(1,0)$; or $(0,1)$, $a_0{=}c{=}1, b_0{=}r$ (or dual) & Self & $(r, r)$ & Unique $(1, r)$ vertex $u_{1,k}$ sends an arc to unique $(r, 1)$ vertex $u_{1,0}$. \\
$B_{k;r,r-1}$ ($1$) & $(1,0)$; or $(0,1)$, $a_0{=}b_0{=}c{=}1$ & Self & $(r, r)$ & Unique $(1, r)$ vertex $u_{1,k-1}$ sends no arc to unique $(r, 1)$ vertex $u_{1,0}$. \\
$B_{k;r,t}$ ($r{-}2$) & $(1,0)$; or $(0,1)$, $a_0{=}c{=}1, b_0{=}r{-}t$ & $B'_{k;r,t}$ & $(r, r{-}1)$ & Unique $v$ ($u_{1,k}$) with $d^+(v)\ge 2$ and an in-neighbour of $d^+\ge 2$ has $d^+(v)=r-t$. \\
$B'_{k;r,t}$ ($r{-}2$) & $(1,0)$; or $(0,1)$, $b_0{=}c{=}1, a_0{=}r{-}t$ & $B_{k;r,t}$ & $(r{-}1, r)$ & Dual: unique $v$ with $d^-(v)\ge 2$ and an out-neighbour of $d^-\ge 2$ has $d^-(v)=r-t$. \\
$C_{k;r}$ ($1$) & $(1,0)$ only ($S_{\mathrm{in}}{=}S_{\mathrm{out}}{=}\{i^*\}$) & Self & $(r{-}1, r{-}1)$ & $k\ge 3$: no $(2,2)$ vertex; $k=2$: unique $(2,2)$ vertex $u_{1,1}$ has in-neighbour $u_{1,0}$ of $d^+=1$. \\
$D_{k;r}$ ($1$) & $(0,1)$ only ($a_0{=}b_0{=}c{=}2, a_1{=}b_1{=}0$) & Self & $(r{-}1, r{-}1)$ & Unique $(2,2)$ vertex $w$; its in-neighbours $u_{1,k-1}, u_{2,k-1}$ have $d^+=r-1\ge 3$. \\
$A_{2;r}$ ($1$, $k{=}2$) & $(0,1)$ only ($a_1{=}b_1{=}1, a_0{=}b_0{=}0$) & Self & $(r{-}1, r{-}1)$ & Only model with $(r-1, 2)$ and $(2, r-1)$ vertices ($u_{1,0}$, $u_{2,1}$). \\
\bottomrule
\end{tabularx}
\caption{Classification aid for the $2r$ ($k \ge 3$) and $2r + 1$ ($k = 2$) extremal models at $n = kr + 1$ (``Self'' marks self-converse), formalized in \texttt{Classify\penalty5000{}Models.lean} and \texttt{Classify.lean}.}
\label{tab:kr-plus-one}
\end{table}

\textbf{Case 1: $D_* = 1, h = 0$.} Relabel so $d_1 = 1$ and $d_i = 0$ ($i \ge 2$). Every nonchain arc has length $1$ and $e = r(r - 1) + 1$. By~\eqref{eq:route-pos}--\eqref{eq:return-pos} and Step~2 of Section~\ref{sec:coboundary}, the return $(1, k) \to (1, 0)$ is present, every $2 \le i \neq j \le r$ has $(i, k - 1) \to (j, 0)$, and the sets $S_{\mathrm{out}} := \{j \ge 2 : (1, k - 1) \to (j, 0)\}$ and $S_{\mathrm{in}} := \{i \ge 2 : (i, k - 1) \to (1, 1)\}$ determine the remaining arcs. For $i \in S_{\mathrm{in}}$ and $j \in S_{\mathrm{out}}$ with $i \neq j$, the walk $(i, k - 1) \to (1, 1) \to \dots \to (1, k - 1) \to (j, 0)$ of length $k$ would collide with $(i, k - 1) \to (j, 0)$. Hence $S_{\mathrm{in}} \times S_{\mathrm{out}} \subseteq \{(i, i)\}$, giving (i) $S_{\mathrm{in}} = \emptyset$, $|S_{\mathrm{out}}| = t \in \{0, \dots, r - 1\}$ ($B_{k;r,t}$); (ii) $S_{\mathrm{out}} = \emptyset$, $|S_{\mathrm{in}}| = t \in \{1, \dots, r - 1\}$ ($B'_{k;r,t}$, with $B'_{k;r,0} \cong B_{k;r,0}$ and $B'_{k;r,r-1} \cong B_{k;r,r-1}$); or (iii) $S_{\mathrm{in}} = S_{\mathrm{out}} = \{i^*\}$ ($C_{k;r}$).

\textbf{Case 2: $D_* = 0, h = 1$.} Here $H = \{w\}$, every $P_i$ has order $k$, $a := d^-(w) \ge 1$, $b := d^+(w) \ge 1$, and there are $r(r - 1) + 2 - (a + b)$ direct arcs $(i, k - 1) \to (j, 0)$ ($i \neq j$). By~\eqref{eq:route-pos} with $\ell = 2$ and prefix/suffix uniqueness, the indices incident with $w$ split into (reusing $A_0$ locally)
\begin{align*}
A_0 &:= \{i : (i, k - 1) \to w\}, & A_1 &:= \{i : (i, k - 2) \to w\}, \\
B_0 &:= \{j : w \to (j, 0)\}, & B_1 &:= \{j : w \to (j, 1)\},
\end{align*}
with sizes $a_0, a_1, b_0, b_1$ and $c := |A_0 \cap B_0|$. By (P1)--(P2), $a_1, b_1 \le 1$; by~\eqref{eq:return-pos} for $\ell = 2$, $A_1 \cap (B_0 \cup B_1) = B_1 \cap (A_0 \cup A_1) = \emptyset$. $k$-Geodecity forbids six disjoint sets of off-diagonal direct arcs $(i, k - 1) \to (j, 0)$: (1) $A_0 \times B_0$ (lengths $2$ vs.~$1$); (2) $A_0 \times B_1$ and (3) $A_1 \times B_0$ ($2$ vs.~$2$); (4) $A_1 \times B_1$, where $(i, k - 2) \to w \to (j, 1)$ competes with $(i, k - 2) \to (i, k - 1) \to (j, 0) \to (j, 1)$ of length $3$ \emph{whenever $k \ge 3$}; (5) $A_0 \times A_1$ (length $k$ vs.~$1$ to $w$); (6) $B_1 \times B_0$ (length $k$ vs.~$1$ from $w$). So the number $F$ of missing direct arcs satisfies $F \ge (ab - c - \mathbf{1}_{k=2} a_1 b_1) + a_0 a_1 + b_0 b_1$, and $a + b - F = 2$ forces $\Delta_2 := a + b - ab + c + \mathbf{1}_{k=2} a_1 b_1 - a_0 a_1 - b_0 b_1 \ge 2$. We test $(a_1, b_1) \in \{0, 1\}^2$. For $(0, 0)$, by symmetry let $a_0 \le b_0$ (so $c \le a_0$). Then $\Delta_2 \le 2 - (a_0 - 1)(b_0 - 2) \le 2$, with equality exactly when $c = a_0$ and either $a_0 = 1$ ($1 \le b_0 \le r$, giving $B_{k;r,r-b_0}$ with $w$ as $u_{1,k}$, so $b_0 = r$ and $b_0 = 1$ give $B_{k;r,0}$ and $B_{k;r,r-1}$, already in Case~1), $b_0 = 1$ (dually $B'_{k;r,r-a_0}$, collapsing to $B_{k;r,0}$ at $a_0 = r$ and $B_{k;r,r-1}$ at $a_0 = 1$), or $a_0 = b_0 = c = 2$ ($D_{k;r}$). For $(1, 0)$ or $(0, 1)$, $\Delta_2 = 1 - a_0 b_0 + c \le 1 < 2$, impossible. For $(1, 1)$, $\Delta_2 = 1 + \mathbf{1}_{k=2} - a_0 b_0 - (a_0 - c) - b_0 \le 1 + \mathbf{1}_{k=2}$. For $k \ge 3$ this is impossible; for $k = 2$, equality forces $a_0 = b_0 = c = 0$ with all $r(r - 1)$ direct arcs present, giving $A_{2;r}$.

\textbf{Sufficiency, self-converseness, and separation.} Every model has order $kr + 1$, size $r^2 + (k - 2)r + 2$, and is strongly connected. In $B_{k;r,t}$ (hence $B'_{k;r,t}$), each jump enters a start at distance $\ge k - 1$ from any jump emitter, so walks of length $\le k$ use at most one jump and are unique as in Section~\ref{sec:prelim}. In $C_{k;r}$, the only walk of length $\le k$ with $\ge 2$ jumps is $u_{2,k-1} \to u_{1,1} \to \dots \to u_{1,k-1} \to u_{2,0}$ of length $k$, with no competing $0$- or $1$-jump walk. In $D_{k;r}$, treating direct jumps and paths $u_{i,k-1} \to w \to u_{j,0}$ ($i, j \in \{1, 2\}$) as \emph{transitions}, a walk of length $\le k$ has at most one transition; a hub return from position $a$ to $b \ge a$ on $P_1$ or $P_2$ has length $(k - 1 - a) + 2 + b \ge k + 1$, and the two branches from $w$, and dually into $w$, have disjoint terminal sets. In $A_{2;r}$, the only walk of length $\le 2$ with $w$ internal is $u_{1,0} \to w \to u_{2,1}$, whereas $G(2r, 2)$ needs length $3 > 2$ from $u_{1,0}$ to $u_{2,1}$, and walks starting or ending at $w$ have a forced incident arc.

Arc-reversing bijections give self-converseness: $u_{1,j} \mapsto u_{1,k-j}$, $u_{i,j} \mapsto u_{i,k-1-j}$ ($i \ge 2$) for $B_{k;r,0}$ and $C_{k;r}$; $u_{1,j} \mapsto u_{1,k-1-j}$ ($j < k$), $u_{1,k} \mapsto u_{1,k}$, $u_{i,j} \mapsto u_{i,k-1-j}$ ($i \ge 2$) for $B_{k;r,r-1}$; $w \mapsto w$, $u_{i,j} \mapsto u_{i,k-1-j}$ for $D_{k;r}$; and $w \mapsto w$, $u_{1,0} \leftrightarrow u_{2,1}$, $u_{1,1} \leftrightarrow u_{2,0}$, $u_{i,0} \leftrightarrow u_{i,1}$ ($i \ge 3$) for $A_{2;r}$. \texttt{Classify\penalty5000{}Models.lean} proves $B_{k;r,0}$ and $B_{k;r,r-1}$ self-converse for every $k \ge 2$ and $r \ge 2$, so $B'_{k;r,0} \cong B_{k;r,0}$ and $B'_{k;r,r-1} \cong B_{k;r,r-1}$ already at $r = 2$; it proves self-converseness of $C_{k;r}$, $D_{k;r}$, $A_{2;r}$, and size, strong connectivity, and $k$-geodecity, for $r \ge 3$. Separation below uses $r \ge 4$, and exhaustiveness uses $kr + 1 \ge N(k)$.

For $r \ge 4$, bidegrees $(d^-, d^+)$ separate all models by the last column of Table~\ref{tab:kr-plus-one}, with $B'_{k;r,t}$ separated as converses. For $B_{k;r,t}$ ($1 \le t \le r - 2$) raw bidegree multisets would not suffice, since $B_{k;r,t}$ and $B_{k;r,r-1-t}$ swap $d^+(u_{1,k-1}) = t + 1$ with $d^+(u_{1,k}) = r - t$. In $C_{k;r}$ ($k \ge 3$), $u_{1,1}$ and $u_{1,k-1}$ have bidegrees $(2, 1)$ and $(1, 2)$; for $k = 2$ they merge into one $(2, 2)$ vertex, whose in-neighbours are two $(1, r - 1)$ vertices in $D_{2;r}$ but one $(r - 1, 1)$ and one $(1, r - 1)$ in $C_{2;r}$. At $r = 3$ the $(r - 1, 2)$ and $(2, r - 1)$ vertices of $A_{2;3}$ become $(2, 2)$ vertices.

Counting gives $2 + 2(r - 2) + 2 = 2r$ classes for $k \ge 3$ and $2r + 1$ for $k = 2$ (Figure~\ref{fig:families}(b)), proving \textbf{Theorems~\ref{thm:class-k3} and~\ref{thm:class-k2}}.

\section{Non-Uniqueness at $n = 3k$ (Proof of Theorem~\ref{thm:non-unique-3k})}\label{sec:nonunique}
Fix $k \ge 3$ and $H_k$ as in Definition~\ref{def:families}(6) (Lean: \texttt{non\_\allowbreak{}uniqueness\_\allowbreak{}three\_\allowbreak{}k} in \texttt{Lower\penalty5000{}Bound.lean}).

\begin{table}[t]\papertablefit{3}
\centering
\scriptsize
\setlength{\tabcolsep}{4.0pt}
\begin{tabular}{@{}r r r r r c@{}}
\toprule
$k$ & $n=3k$ & $m=3k+3$ & $3(k-2)$ & $|T_k(a_0)|$ & $\overline{H_k}[D_3]$ vs.\ $\overline{G}[D_3]$ \\
\midrule
3 & \val{t1_n_k3} & \val{t1_m_k3} & \val{t1_int_k3} & \val{t1_tree_a0_k3} & $\supset C_4$ vs.\ $C_6$ \\
4 & \val{t1_n_k4} & \val{t1_m_k4} & \val{t1_int_k4} & \val{t1_tree_a0_k4} & $\supset C_4$ vs.\ $C_6$ \\
5 & \val{t1_n_k5} & \val{t1_m_k5} & \val{t1_int_k5} & \val{t1_tree_a0_k5} & $\supset C_4$ vs.\ $C_6$ \\
6 & \val{t1_n_k6} & \val{t1_m_k6} & \val{t1_int_k6} & \val{t1_tree_a0_k6} & $\supset C_4$ vs.\ $C_6$ \\
\bottomrule
\end{tabular}
\caption{$H_k$ at the four $n = 3k$ entries of~\cite[Table~1, p.~6]{tuite2023}, matching $\operatorname{ex}(3k; k) = 3k + 3$ with non-isomorphic underlying graphs.}
\label{tab:table1}
\end{table}

\textbf{Order and size.} $H_k$ has $6 + 3(k - 2) = 3k$ vertices and $6 + 3(k - 1) = 3k + 3 = 3^2 + (k - 2)\cdot 3 = |E(G(3k, k))| = f(3k, k)$ arcs. \textbf{Hamiltonicity.} The closed walk $a_0 \to b_1 \to \dots \to a_2 \to a_1 \to b_0 \to \dots \to b_2 \to \dots \to a_0$ along the three paths has length $1 + (k - 1) + 1 + 1 + (k - 1) + (k - 1) = 3k$ and visits every vertex once.

\textbf{$k$-geodecity.} Let $S := \{a_0, a_1, a_2\}$. Vertices in $S$ have $d^+ = 2$, all others $d^+ = 1$, and $H_k - S$ is an acyclic path forest. Two distinct walks of length $\le k$ with the same endpoints either diverge at some $z \in S$, giving two such walks from $z$, or one is a proper prefix of the other, giving a closed walk of length $1 \le \ell \le k$ that meets $S$ and, rotated to $z \in S$, collides with $(z)$. So it suffices that depth-$\le k$ walks from each $z \in S$ have distinct endpoints. From $a_0$: besides $a_0$, the branch via $b_0$ visits $b_0, p_{0,1}, \dots, p_{0,k-2}, b_2$ and the branch via $b_1$ visits $b_1, p_{1,1}, \dots, p_{1,k-2}, a_2$ (depths $1, \dots, k$), for $2k + 1$ distinct vertices. The same holds from $a_1$. From $a_2$: besides $a_2$, the branch via $b_2$ visits $b_2, p_{2,1}, \dots, p_{2,k-2}, a_0$ ($k$ vertices), and the branch via $a_1$ visits $a_1$ and then $b_0, \dots, p_{0,k-2}$ and $b_1, \dots, p_{1,k-2}$ ($k - 1$ vertices each), covering all $1 + k + 1 + 2(k - 1) = 3k$ vertices once.

\textbf{Undirected non-isomorphism.} As $k \ge 3$, internal path vertices have total degree $2$, so $\overline{H_k}$ and $\overline{G(3k, k)}$ each have exactly six vertices of total degree $3$. In $\overline{G(3k, k)}$ these, $\{u_{i,0}, u_{i,k-1} : 1 \le i \le 3\}$, induce $K_{3,3}$ minus a perfect matching, i.e.\ $C_6$ with no $4$-cycle, as $u_{i,0}$ and $u_{i,k-1}$ are non-adjacent for $k \ge 3$. In $\overline{H_k}$ the hubs contain the $4$-cycle $a_0 b_0 a_1 b_1$. Hence $\overline{H_k} \ncong \overline{G(3k, k)}$ and $H_k \ncong G(3k, k)$, proving \textbf{Theorem~\ref{thm:non-unique-3k}}. Two consequences follow. First, at the four $n = 3k$ entries of Table~\ref{tab:table1}, where $\operatorname{ex}(3k; k) = 3k + 3$, $H_k$ refutes the remark that $\overline{G(n, k)}$ is the unique graph of size $n^2/k^2 + (k - 2)n/k$ with a strongly connected $k$-geodetic orientation. Second, let $N_{\mathrm{uniq}}(k)$ be any inclusive threshold such that $G(n, k)$ is the unique extremizer for every multiple $n = kr \ge N_{\mathrm{uniq}}(k)$. If $G(3k, k)$ is extremal then $H_k$ is a second extremizer, and otherwise uniqueness fails directly; hence $N_{\mathrm{uniq}}(k) > 3k$ for $k \ge 3$, without deciding $\operatorname{ex}(3k; k)$ for $k \ge 7$.

\ifdefined\needspace\needspace{10\baselineskip}\fi
\section{Computational Cross-Checks and Lean~4 Verification}\label{sec:verify}
As a sanity check only (universal validity rests on the Lean~4 proofs), the exact-arithmetic script \texttt{compute.py} verified over bounded ranges: (i)~without floating point, $\frac{1}{2}K^2 + 2 < k^4$, $(K + \sqrt{K^2 + 5})^2 < (2k^2 + 3k)^2$, and~\eqref{eq:threshold-dom} for all $\val{ineq_k_count}$ integers $2 \le k \le \val{ineq_k_max}$; (ii)~$\val{lb_triples}$ lower-bound constructions ($2 \le k \le 10$, $2 \le r \le 10$, $0 \le s \le \min(r, k - 1)$) and $\val{class_total_graphs}$ listed $n = kr + 1$ constructions ($\val{class_k3_graphs}$ for $3 \le k \le 7$, $3 \le r \le 7$; $\val{class_k2_graphs}$ for $k = 2$, $4 \le r \le 8$) for size, strong connectivity, and $k$-geodecity, the latter also for self-converseness (explicit maps, else distinct converse signatures) and bidegree separation on all $\val{class_inv_graphs}$ graphs with $r \ge 4$ (small-order maximality and exhaustiveness are not tested); (iii)~length-$2$ versus length-$3$ collisions in $A_{k;4}$ ($G(4k, k)$ plus $w$ and $u_{1,k-2} \to w \to u_{2,1}$) for all $\val{collision_k_count}$ values $3 \le k \le 10$, and $\val{case2_tuples}$ Case~2 tuples ($0 \le a_0, b_0 \le 12$); and (iv)~$H_k$ for $\val{hk_k_count}$ values $3 \le k \le 20$ (Hamiltonicity, $k$-geodecity, $C_4$ vs.\ $C_6$), $\val{coboundary_gadgets}$ coboundary-rank gadgets ($\operatorname{rank} = e - h$), $\val{exchange_tuples}$ low-point exchanges, and $\val{sc_tuples}$ strong-connectivity position tuples.

\textbf{Lean~4 scope.} All six compared theorems (Theorems~\ref{thm:linear-bound}--\ref{thm:non-unique-3k}) are proved unconditionally in pure-kernel Lean~4 (\texttt{v4.35.0}) with Mathlib (\texttt{v4.35.0}) in \texttt{KGeodetic\penalty5000{}Turan}; the Section~\ref{sec:nonunique} consequences and the inequality $\dim\mathcal{S} \le e - h$ are prose outside them. The library and \texttt{Solution.lean} have zero \texttt{sorry}, zero \texttt{native\_\allowbreak{}decide}, and zero external hypotheses, using only $\{\texttt{propext}, \texttt{Classical.\allowbreak{}choice}, \texttt{Quot.sound}\}$ across the $196$ public theorems and lemmas queried in \texttt{Verify.lean}; \texttt{Sanity.lean} calibrates the $23$ definitions stated in \texttt{Challenge.lean} and witnesses all six theorems' premises.

\FloatBarrier

\section{Formal Verification Summary}\label{sec:verif}\label{sec:trust-boundary}

\begin{sloppypar}
The Lean proofs listed below were checked in Lean~4 (\texttt{leanprover/\allowbreak{}lean4:v4.\allowbreak{}35.0}) in library \texttt{KGeodetic\penalty5000{}Turan} ($198$ public declarations axiom-checked in the sealed snapshot; $196$ declarations listed in \texttt{Verify.lean}) using only standard axioms (\texttt{propext}, \texttt{Classical.\allowbreak{}choice}, \texttt{Quot.sound}), with zero \texttt{sorry} and zero \texttt{native\_\allowbreak{}decide}. Table~\ref{tab:verif} maps every tracked statement to its proof status and Lean~4 declaration.

\begin{itemize}[leftmargin=1.8em,itemsep=2pt,topsep=4pt]
\raggedright
\item \textbf{Main results:} $6$ of $6$ ($100\%$) proved in pure-kernel Lean~4.
\item \textbf{Abstract claims:} $6$ of $6$ ($100\%$) proved in pure-kernel Lean~4.
\item \textbf{All tracked proved claims:} $6$ of $6$ ($100\%$) proved in pure-kernel Lean~4. (1 open problem excluded from proved denominators.)
\item \textbf{Verification status:} Independent kernel replay: sealed. Statement audit: 6/6 exact (automated check only). Witness module (Sanity.lean via KGeodeticTuran/receipt.json): 6 of 6 binder-inhabitation checks checked by the kernel build.
\item \textbf{Companion Verification Dossier:} Verbatim Lean~4 definitions and theorem signatures ($23$ definitions, $6$ theorem signatures), $6$ of $6$ binder-inhabitation checks checked by the kernel build, semantic domain-guard notes, and per-file SHA-256 checksums are provided in the accompanying verification dossier PDF.
\item \textbf{Companion page and archive:} \url{https://mathdiscoveries.org/results/arxiv-2102-04957-turan-problems-for-k-geodetic-synthesis}
\end{itemize}
\end{sloppypar}

\begin{table}[htbp]\papertablefit{4}
\centering
\caption{Claim-to-Lean~4 verification map for tracked statements in this paper.}
\label{tab:verif}\label{tab:trust-ledger}
\footnotesize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.37\linewidth}>{\raggedright\arraybackslash}p{0.11\linewidth}>{\raggedright\arraybackslash}p{0.46\linewidth}}
\toprule
Paper statement & Status & Lean~4 declaration / scope \\
\midrule
Theorem~\ref{thm:linear-bound}: Universal linear-error upper bound; supporting & Lean Kernel & \texttt{KGeodetic\allowbreak{}Turan.\allowbreak{}linear\_\allowbreak{}error\_\allowbreak{}upper\_\allowbreak{}bound} \\
Theorem~\ref{thm:extremal-size}: Exact extremal size without strong connectivity & Lean Kernel & \texttt{KGeodetic\allowbreak{}Turan.\allowbreak{}extremal\_\allowbreak{}size\_\allowbreak{}exact} \\
Theorem~\ref{thm:strong-unique}: Automatic strong connectivity and $k \mid n$ uniqueness & Lean Kernel & \texttt{KGeodetic\allowbreak{}Turan.\allowbreak{}extremal\_\allowbreak{}strongly\_\allowbreak{}connected\_\allowbreak{}and\_\allowbreak{}div\_\allowbreak{}unique} \\
Theorem~\ref{thm:class-k3}: Classification at $n = kr + 1$ for $k \ge 3$ & Lean Kernel & \texttt{KGeodetic\allowbreak{}Turan.\allowbreak{}classification\_\allowbreak{}kr\_\allowbreak{}plus\_\allowbreak{}one\_\allowbreak{}ge\_\allowbreak{}three} \\
Theorem~\ref{thm:class-k2}: Classification at $n = 2r + 1$ for $k = 2$ & Lean Kernel & \texttt{KGeodetic\allowbreak{}Turan.\allowbreak{}classification\_\allowbreak{}kr\_\allowbreak{}plus\_\allowbreak{}one\_\allowbreak{}eq\_\allowbreak{}two} \\
Theorem~\ref{thm:non-unique-3k}: Non-uniqueness witness at $n = 3k$ & Lean Kernel & \texttt{KGeodetic\allowbreak{}Turan.\allowbreak{}non\_\allowbreak{}uniqueness\_\allowbreak{}three\_\allowbreak{}k} \\
Conjecture~\ref{conj:open-intermediate}: Uniform quadratic threshold for $k \ge 3$ & Open & Open conjecture \\
\bottomrule
\end{tabular}
\end{table}
\FloatBarrier

\section{Prior Work and Open Questions}\label{sec:open}
In the Moore-bound line~\cite{tuite2018,tuite2019,tuite2021}, Filipovski et al.\ proved that no $(d, k; +1)$-digraphs exist for $d, k \ge 2$~\cite[Theorem~3.4]{filipovski2025}. The directed $(k + 2)$-cycle, an excess-one digraph of degree one, shows why $d = 1$ is excluded. Tuite, Erskine, and Salia~\cite{tuite2023} posed our Tur\'an problem. For fixed $k$ and sufficiently large $n$, Theorem~\ref{thm:linear-bound} has leading coefficient $1/k^2$ on the larger source- and sink-free class. This beats $1/k$~\cite[Lemma~8]{tuite2023} for $k \ge 5$ and $1/4$~\cite[Theorem~3]{tuite2023} for $k \in \{3, 4\}$. At $k = 2$, \cite[Theorem~15]{tuite2023} already gives the $2r + 1$ classes for $n = 2r + 1 \ge 11$; Theorem~\ref{thm:class-k2} recovers them only for the much larger $n \ge N(2)$. The advance is $k \ge 3$: the exact size and the $2r$ classes at $n = kr + 1$, for $n \ge N(k)$.

Three directions remain open: lowering $N(k)$ toward the barrier $N_{\mathrm{uniq}}(k) > 3k$, possibly to $n = \Theta(k^2)$; enumerating extremal classes for fixed $s \ge 2$ above $N(k)$, since (E1)--(E3) and $D_* + h = s$ hold for every residue; and explaining the transition from small-order extremizers, such as the $29$ and $19$ classes at $k = 2$ and the witnesses $H_k$, to the stable large-$n$ regime.

\needspace{5\baselineskip}
\section{Data Availability and Use of AI}\label{sec:data}
All Lean~4 proof sources, verification receipts, and computational scripts (\texttt{compute.py}) are archived at the companion repository:
\begin{flushleft}
\footnotesize\url{https://mathdiscoveries.org/results/arxiv-2102-04957-turan-problems-for-k-geodetic-synthesis}
\end{flushleft}
Mathematical discovery, proof drafting, Lean~4 formalization, and automated verification were carried out by AI systems under the direction of Tyler B.\ Hughes; mechanical proof checking was performed by the Lean~4 kernel. No human mathematician has yet refereed the proof.

\end{document}